\documentclass[12pt]{article}
\usepackage{mathrsfs,amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm,enumitem,booktabs}
\usepackage[
  backend=biber,
  style=alphabetic,
  sorting=nyt,
  maxnames=99,
  giveninits=true,
  doi=true,
  url=false,
  isbn=false,
  eprint=true
]{biblatex}
\AtBeginBibliography{\raggedright}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\setlist[enumerate,1]{label=\textup{(\roman*)}}
\newcommand{\Sps}{\mathcal S}
\newcommand{\Spi}{\mathcal S_\pi}
\newcommand{\Fn}{\mathcal F_n}
\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\X}{\mathcal X}

\newcommand{\Z}{\mathcal Z}

\newcommand{\coh}{\mathrm{coh}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\id}{\mathrm{id}}
\DeclareMathOperator{\Map}{Map}
\DeclareMathOperator{\Fun}{Fun}
\DeclareMathOperator{\Nat}{Nat}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\Mod}{Mod}
\DeclareMathOperator{\Sec}{Sec}
\DeclareMathOperator{\sk}{sk}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator*{\colim}{colim}

\hypersetup{pdftitle={Higher Galois Recognition and Parameter Descent},pdfauthor={Zhenyu Sun}}
\title{Higher Galois Recognition and Parameter Descent\\[4pt]
\large Model groupoids and finite homotopy semantics, II}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $\mathcal X$ be a bounded coherent $\infty$-topos and $n\geq0$.
We give a criterion for its coherent $n$-truncated objects to be
families of $\pi$-finite $n$-types over a $\pi$-finite $(n+1)$-type
$M$. In this subcategory the terminal object must admit a finite
cover such that every object in each resulting slice has a finite
cover by sections. Exact models then recover $M$. In a simplicial presentation,
descent uses degrees through $n+2$ for objects and $n+1$ for maps.
Both bounds are attained for $C_2$-actions.

For an exact functor $F$ between such categories, the sections
acquired after applying $F$ are represented by $F_!(1)$. This
parameter classifies slice factorizations. For continuous families
over profinite bases it becomes a pro-object, represented by a
single object precisely when the second functor in some such
factorization is fully faithful.

We also determine the space of marked lifts of an exact functor
through an abelian Postnikov stage. In a cyclic example the action
on components is trivial in odd degree, yet forgetting the marking
can retain a nonzero Postnikov class in the identity component of
the self-equivalence space.
\end{abstract}

\tableofcontents

\section{Introduction}

Let $G$ be a finite group. There are two ways to use the regular
$G$-set in studying finite $G$-sets. Mapping out of it recovers the
underlying set. Taking the slice over it removes the action, since
a $G$-set over $G$ is determined by its fibre at the identity.
The automorphisms of the regular set still record the group, acting
by right translations.

Now suppose we are given a category without a distinguished
forgetful functor. How can we recognize an object that plays the
part of the regular set? Consider what happens in its slice.
A finite set can be covered by a finite collection of points.
The same is true of a $\pi$-finite space if by a cover we mean a
map surjective on components. Such a cover says nothing directly
about the higher homotopy of a component. The useful observation
is that the hypothesis applies again to the spaces of paths
between the chosen points. These have one less degree of homotopy.
This is the induction underlying the recognition theorem.

\subsection{Recognizing the base from sections}

Fix $n\geq0$ and write $\Fn=\mathcal S_{\pi,\leq n}$ for the
$\infty$-category of $\pi$-finite $n$-types. For a space $M$ set
\[
             \mathcal L_n(M)=\Fun(M,\Fn).
\]
An exact functor preserves finite limits, finite coproducts and
effective epimorphisms. We retain all natural transformations and
higher homotopies between such functors.

Take a bounded coherent $\infty$-topos $\X$ and put
$\C=\X^{\coh}_{\leq n}$. To allow several components we replace the
single regular object by finitely many noninitial $P_i\in\C$ with
an effective epimorphism
\[
              \coprod_{i\in I}P_i\longrightarrow1.
\]
Require that every object of each slice $\C/P_i$ admit an effective
epimorphism from a finite coproduct of the terminal object of that
slice. We call this a \emph{finite local-section atlas}. The same
$P_i$ must work for all the objects of the slices.

Theorems~\ref{hr:thm-atlas} and~\ref{hr:thm-models} and
Proposition~\ref{hc:prop-converse} characterize the existence of
such an atlas. It is equivalent to
\begin{equation}\label{eq:intro-recognition}
          \C\simeq\mathcal L_n(M)
\end{equation}
for a $\pi$-finite $(n+1)$-type $M$. The entire category of exact
models $\C\to\Fn$ is then equivalent to the space $M$. In fact
each model is represented by some $P_i$. The order of the variables
in Yoneda's formula
\begin{equation}\label{eq:intro-model-maps}
 \Nat\bigl(\Map_\C(P_i,-),\Map_\C(P_j,-)\bigr)
       \simeq\Map_\C(P_j,P_i)
\end{equation}
explains why we must pass to the opposite of the groupoid of atlas
objects. The assertion that every arrow between these objects is
invertible is part of the proof.

To\"en~\cite{ToenGalois} relates endomorphisms of a fibre functor
to loop spaces. Hoyois~\cite{HoyoisHigherGalois} identifies finite
locally constant sheaves with finite representations of the
fundamental pro-$\infty$-groupoid. Our input consists of \emph{all}
coherent objects in the prescribed truncation range. The section
condition forces their local constancy and gives a single
$\pi$-finite space representing the models. We use the results on
coherent and Stone $\infty$-topoi in \emph{Exodromy}~\cite{BGHExodromy}
and the finiteness results of Anel~\cite{AnelPiFinite}.

\subsection{Two consecutive bounds}

The mapping spaces in $\Fn$ are $n$-truncated. Its space of objects
and equivalences is truncated one degree higher, since the loops at
an object are its self-equivalences. This accounts for two shifts
in the answer. First, the category of families sees the base through
degree $n+1$. Second, the descent computation for objects needs one
more simplicial degree than the computation for maps. For a degreewise
finite Kan presentation $G_\bullet$ of $M$ we obtain
\begin{equation}\label{eq:intro-finite}
       \C\simeq
       \lim_{[q]\in\Delta_{\leq n+2}}\Fn^{G_q}.
\end{equation}
For maps between given objects it suffices to stop at $n+1$.
The upper bounds come from totalization of truncated spaces
\cite{AnelPiFinite,HesselholtPstragowskiDirac}. To test sharpness
we exhibit a partial map between genuine actions and a partial
object that fails to extend even up to equivalence. Both examples
use $C_2$ (Proposition~\ref{hs:prop-sharp-actions}). The bounds
presuppose a valid presentation. In particular the pentagon for a
proposed associator still has to be checked
(Remark~\ref{hx:pentagon}). Section~\ref{sec:comparison} gives a
comparison criterion when the point atlas is not part of the data.

There is a simple test of the first shift. On $K(A,2)$, for a
nonzero finite abelian group $A$, every finite-set family is
constant. On allowing groupoid fibres, the point
$*\to K(A,2)$ becomes an object with self-equivalence space $BA$.
Even the homotopy groups of the base together with their action
need not suffice to specify the family category.
Sections~\ref{hx:section-em} and~\ref{hx:section-k} give the point
calculation and a pair of two-types distinguished by their
associators.

\subsection{The parameter of a functor}

For a subgroup $H\leq G$, the orbit $G/H$ represents the new
sections of a finite $G$-set $A$ after restriction,
\begin{equation*}
 \Hom_G(G/H,A)\cong A^H.
\end{equation*}
In the first paper of this series we asked when an object of
the restricted category comes from the original one
\cite{SunDefinabilityLifting}. Here we ask how to recover the
parameter $G/H$ from the functor itself.

Let $F:\C\to\D$ be exact between categories recognized at the same
level $n$. It has a left adjoint $F_!$. The analogue of $G/H$ is
$P_F=F_!(1_\D)$, so
\begin{equation}\label{eq:intro-universal-parameter}
 \Map_\C(P_F,A)\simeq\Map_\D(1_\D,F(A)).
\end{equation}
A point of this space also specifies a factorization through
$\C/A$. The data include an identification of the composite with
$F$. Taking the identity of $P_F$ gives the factorization
\begin{equation}\label{eq:intro-parameter-factor}
       \C\longrightarrow\C/P_F\longrightarrow\D
\end{equation}
whose second functor is fully faithful. This property characterizes
the factorization up to contractible choice
(Theorem~\ref{thm:universal-parameter}).

If $F=f^*$, the fibre of $P_F$ at $x$ is
$\tau_{\leq n}\operatorname{hofib}_x(f)$. For instance, evaluation
at the point of $K(A,2)$ at level one gives precisely the point
object above. Its fibre is connected, but it has no global section.
The distinction between a contractible fibre and a nonempty one
occurs categorically in the two criteria
\[
 \begin{aligned}
 F\text{ is fully faithful}
     &\quad\Longleftrightarrow\quad P_F\simeq1_\C,\\
 F\text{ is conservative}
     &\quad\Longleftrightarrow\quad P_F\to1_\C
                              \text{ is an effective epimorphism}.
 \end{aligned}
\]
In the conservative case the powers of $P_F$ give a descent diagram
with the same two cutoffs. For composable exact functors at the
same level and for the functor $F_A$ on slices we have
\[
             P_{GF}\simeq F_!P_G,
       \qquad P_{F_A}\simeq(A\times P_F\to A).
\]

\subsection{Lifting through one more degree}

We can also keep the functor at a lower level fixed and ask which
functors induce it one level higher. For $r\geq2$ let $X,Y$ be
$\pi$-finite $r$-types with $(r-1)$-truncations $B_X,B_Y$,
top local systems $A_X,A_Y$ and Postnikov classes
$\kappa_X,\kappa_Y$. By recognition the lower exact functor
corresponds contravariantly to a map $f:B_Y\to B_X$. Prescribe
also $\alpha:A_Y\to f^*A_X$. We can now compare both classes on
the same base with the same coefficients. Their difference is
\begin{equation}\label{eq:intro-postnikov-obstruction}
 f^*\kappa_X-\alpha_*\kappa_Y
       \in H^{r+1}(B_Y;f^*A_X).
\end{equation}
Vanishing gives existence. A lift with the specified markings
remembers a path of sections from $\alpha_*\kappa_Y$ to
$f^*\kappa_X$. Theorem~\ref{thm:relative-postnikov-lifts}
identifies the \emph{space} of lifts with this path space, using
the classification of Eilenberg--Mac Lane fibrations and their
sections~\cite{MollerSections,MollerSchererPostnikov}. When nonempty
it is a torsor for $\Gamma_{B_Y}K_{B_Y}(f^*A_X,r)$. Its components
form an $H^r$-torsor, and at any lift the higher groups are
$H^{r-i}$ for $1\leq i\leq r$. The lower map and the band map
decide full faithfulness and invertibility.

For the sign action on $\Z/4$ in
Proposition~\ref{prop:twisted-postnikov-parity}, the lower identity
admits a fully faithful lift exactly in odd degrees. A second effect
appears when we forget a marking. In the cyclic examples of
Section~\ref{sec:cyclic-lifting} at an odd prime $p$, the action
on components can be trivial while higher transport still changes
the answer. For $r=2j-1$ the $p$-adic valuation of $j$ enters the
homotopy type of the identity component
(Corollary~\ref{cor:cyclic-padic-component}). Its fundamental group
can be $C_{p^2}$ or $C_p\times C_p$. At $j=p$ a nonzero Postnikov
class of the original space reappears inside this component
(Example~\ref{ex:cyclic-gauge-frobenius}).

\subsection{Uniform finite covers over profinite bases}

A finite continuous $\Z_p$-set becomes trivial after restriction
to $p^r\Z_p$ for some $r$. Finitely many such sets admit a common
$r$. The next regular quotient $\Z_p/p^{r+1}\Z_p$ already prevents
this $r$ from working for every set. This is the distinction between
a choice of parameters for each finite list and the uniform choice
required by the atlas condition.

For a profinite $(n+1)$-type $P=\{P_i\}$, put
\[
        \mathcal C_n(P)=\colim_i\mathcal L_n(P_i),
\]
with transition functors given by pullback. Higher Stone duality in
this range identifies its space of models as
\[
              \Mod_n(\mathcal C_n(P))\simeq\lim_iP_i.
\]
Every finite list of objects becomes constant on the members of
some finite coherent cover. By Theorem~\ref{pf:thm-uniform} a finite
local-section atlas exists precisely when this model space is
$\pi$-finite, or equivalently when $P$ is represented by a single
$\pi$-finite $(n+1)$-type.

For an individual exact functor the question is more specific.
The right side of~\eqref{eq:intro-universal-parameter} is always
represented by a pro-object in this setting. It comes from one
object exactly when $F$ admits a slice factorization with fully
faithful second functor (Proposition~\ref{pf:prop-pro-parameter}).
For the forgetful functor on finite continuous $\Z_p$-sets, the
tower of regular quotients itself takes the place of the regular set
with which we began.

\section{Finite homotopy semantics and effective quotients}
\label{sec:foundations}

The quotient of a finite equivalence relation is a finite set. Change the relation to a groupoid, still with finitely many objects and arrows, and the same construction can produce a space with a fundamental group. For example, the groupoid with a single object and automorphism group~$H$ has quotient~$BH$. If~$H$ is finite and nontrivial, every term of its nerve belongs to~$\mathcal F_0$ and the quotient does not. To reconstruct objects with a prescribed truncation bound, we need to know exactly when forming a quotient respects that bound.

We use categories, limits, colimits and mapping spaces in the~$\infty$-categorical sense unless otherwise specified, working in fixed universes and choosing small representatives of essentially small categories. A family covers if the map from its coproduct is an effective epimorphism, that is, exhibits its target as the quotient of its \v{C}ech nerve. In spaces it suffices to meet every component.

Write~$\Spi$ for the category of~$\pi$-finite spaces. Such a space has finitely many components, finite homotopy groups and some finite truncation bound. We allow the empty space. Finite limits and finite coproducts stay in~$\Spi$, as do mapping spaces by~\cite[Proposition~3.4.4]{AnelPiFinite}. Over a~$\pi$-finite base the total space is~$\pi$-finite exactly when all the fibres are. Fix~$n\geq0$. In~$\Fn=\mathcal S_{\pi,\leq n}$ we bound the truncation degree uniformly, leaving the orders of the groups unrestricted. We call a category \emph{locally~$n$-truncated} if its mapping spaces are~$n$-types. For example,~$\Fn$ is locally~$n$-truncated. Its core, the space of objects and equivalences, is an~$(n+1)$-type.

For a bounded coherent~$\infty$-topos~$\X$, put
\[
 \C=\X^{\coh}_{\leq n}.
\]
Here boundedness means that~$\X$ is a limit of topoi of finite localic degree. Recall the inductive definition of coherence~\cite[Sections~3.2--3.3]{BGHExodromy}. A topos is~$0$-coherent if every cover of~$1$ has a finite subcover. An object is~$m$-coherent when its slice is~$m$-coherent. For~$(m+1)$-coherence of the topos, every object must admit a cover by~$m$-coherent objects and these objects must be closed under finite products. Coherence imposes the condition for every~$m\geq0$.

The truncated coherent objects together form a bounded~$\infty$-pretopos~\cite[Section~3.8]{BGHExodromy}. At the fixed level~$n$, the full subcategory~$\C$ is still closed under finite limits and finite coproducts, and we compute effective epimorphisms in~$\X$. The constant-object functor~$\Delta:\Sps\to\X$ preserves finite limits and all colimits. It carries~$\Fn$ into~$\C$, since the geometric morphism~$\X\to\Sps$ has Stone target and is therefore coherent~\cite[Corollary~4.4.15]{BGHExodromy}.

\subsection{The diagonal of a quotient}

The automorphisms that contributed to~$\pi_1(BH)$ were arrows with both ends fixed. In higher degrees the relevant quantity is the truncation degree of the space of arrows between two fixed objects.

\begin{definition}
A groupoid object $R_\bullet$ in a category with finite limits is
\emph{$n$-efficient} if its arrow-to-endpoint map
\[
 R_1\longrightarrow R_0\times R_0
\]
is $(n-1)$-truncated. For $n=0$, this says that the relation is
a monomorphism.
\end{definition}

The diagonal of a~$k$-truncated map is~$(k-1)$-truncated, and conversely, for~$k\geq-1$. Iteration reduces truncatedness to an equivalence test. Consequently a finite-limit functor preserves the condition in the definition, and a conservative finite-limit functor also reflects it.

\begin{lemma}[Quotients in the fixed range]\label{lem:efficient-quotient}
An $n$-efficient groupoid object in $\C$ has an effective quotient
in $\C$, computed in $\X$. An $n$-efficient groupoid object in
$\Fn$ has a $\pi$-finite $n$-truncated quotient, computed in spaces.
\end{lemma}

\begin{proof}
Realize~$R_\bullet$ in~$\X$ and denote its quotient by~$Q$. Effectivity identifies~$R_1$ with~$R_0\times_QR_0$ and makes~$R_0\to Q$ an effective epimorphism~\cite[Sections~6.1--6.2]{LurieHTT}. Pulling the diagonal of~$Q$ back to~$R_0\times R_0$ therefore gives precisely the endpoint map. As truncatedness is local for effective epimorphisms~\cite[Proposition~6.2.3.17]{LurieHTT}, efficiency is equivalent to~$n$-truncatedness of~$Q$. Closure of the bounded coherent category under effective groupoid quotients gives coherence~\cite[Section~3.8]{BGHExodromy}.

In spaces the same diagonal argument gives the bound on the homotopy groups. To check their orders, choose a point of~$R_0$ above each component of~$Q$. This requires only finitely many points, since~$\pi_0R_0$ surjects onto~$\pi_0Q$. At such a point the fibre of~$R_0\to Q$ is a fibre of~$R_1\to R_0$ and hence~$\pi$-finite. The homotopy exact sequence gives finiteness in all positive degrees. In degree one, specifically, the image of~$\pi_1R_0$ is finite and its cosets in~$\pi_1Q$ correspond to elements in the orbit of the chosen component of the fibre.
\end{proof}

\begin{remark}[The effective epimorphisms are intrinsic]
The endpoint map of the \v{C}ech nerve of any~$A\to B$ in~$\C$ is a pullback of the diagonal of~$B$. This nerve is thus~$n$-efficient. By Lemma~\ref{lem:efficient-quotient} its ambient quotient belongs to~$\C$, where it still has the universal property of a quotient by fullness. Testing whether the comparison to~$B$ is an equivalence consequently gives the same answer in either category. In particular an equivalence of such categories preserves effective epimorphisms.
\end{remark}

\subsection{Descent in the coherent subcategory}

Having formed a quotient, we can use its presenting cover to describe objects over it. For the terminal quotient the description takes the following form.

\begin{lemma}[Coherent descent along a finite atlas]
\label{lem:coherent-descent}
Let $P=\coprod_{i\in I}P_i\to1$ be an effective epimorphism
with $I$ finite and $P_i\in\C$. Then
\[
 \C\simeq\lim_{[q]\in\Delta}\C/P^{q+1}.
\]
For $P_i\in\C$, the category $\C/P_i$ identifies with the
coherent $n$-truncated objects of the slice $\X/P_i$.
\end{lemma}

\begin{proof}
For a map to~$P_i$, truncatedness in the slice and truncatedness of the total object agree in degree~$n$ because~$P_i$ is itself~$n$-truncated~\cite[Lemma~5.5.6.14]{LurieHTT}. Coherence agrees by~\cite[Paragraph~3.3.7]{BGHExodromy}. Both observations also apply to the finite powers of~$P$.

Effective descent in~$\X$ reconstructs an object~$Y$ from a compatible family in the displayed limit. We know that~$Y\times P$ is coherent and~$n$-truncated. Truncatedness descends along~$P\to1$. For coherence, the cover~$Y\times P\to Y$ has coherent source and its self-intersection is~$(Y\times P)\times P$, also coherent. The local criteria of~\cite[Lemmas~3.6.2--3.6.3]{BGHExodromy} give first~$0$-coherence of~$Y$ and then~$m$-coherence for every positive~$m$. Thus the ambient descent equivalence restricts to the full subcategories in the statement.
\end{proof}

\section{Finite parameters on a coherent slice}
\label{hr:sec-local}

Suppose a slice of~$\X$ has the property that every coherent~$n$-truncated object is covered by finitely many sections. What information can remain in such an object? Even if the sections are known, two of them may be joined by a space of paths. This space has a lower truncation degree. We can exploit the decrease provided that, once the path objects have been recognized as constants, we can also recognize the maps between them.

Let~$\mathcal Y$ be a nondegenerate~$\infty$-topos. Write its constant-object and global-section functors as
\[
 c:\mathcal S\rightleftarrows\mathcal Y:\Gamma.
\]
Since~$c$ preserves all colimits, it preserves the empty object. Since~$0$ is strict and~$0\not\simeq1$, we have~$\Gamma(0)=\varnothing$. These observations already settle one half of the comparison on components.

\begin{lemma}[Components of finite parameters]
\label{hr:lem-components}
Suppose that, for every $K\in\mathcal F_n$, the unit induces a
surjection
\begin{equation}\label{hr:eq-local-components}
 \pi_0K\longrightarrow\pi_0\Gamma(cK).
\end{equation}
Then the unit $K\to\Gamma(cK)$ is an equivalence for every
$K\in\mathcal F_n$. Consequently
\[
 c:\mathcal F_n\longrightarrow\mathcal Y
\]
is fully faithful.
\end{lemma}

\begin{proof}
Let~$a,b\in K$ lie in different components. Their path space is empty. The internal path object between the induced sections of~$cK$ is therefore~$c(\varnothing)=0$, by left exactness of~$c$. Applying~$\Gamma$ leaves an empty path space. Thus the unit is always injective on components.

To see what surjectivity adds, fix~$a\in K$. Both functors preserve finite limits, so for~$k\geq1$ we have
\[
 \Omega^k_{c(a)}\Gamma(cK)
       \simeq\Gamma\bigl(c(\Omega_a^kK)\bigr).
\]
Under this identification the~$k$-fold loop of the unit is the unit for~$\Omega_a^kK$. This space is again in~$\mathcal F_n$. Hence~\eqref{hr:eq-local-components}, together with injectivity, gives a bijection on components after each looping, or an isomorphism on~$\pi_k$ of the original spaces. The unit is an equivalence, and for~$U,V\in\mathcal F_n$ we obtain
\[
 \operatorname{Map}_{\mathcal Y}(cU,cV)
 \simeq\operatorname{Map}_{\mathcal S}(U,\Gamma(cV))
 \simeq\operatorname{Map}_{\mathcal S}(U,V).
\]
\end{proof}

The test on components works because it applies to an entire collection of spaces closed under looping. Requiring it only of finite sets would leave the positive homotopy groups untouched.

Assume now that~$\mathcal Y$ is coherent. Since~$\mathcal Y\to\mathcal S$ has Stone target, all the~$cK$ in the lemma are coherent~\cite[Corollary~4.4.15]{BGHExodromy}. In particular we can apply the covering hypothesis to the path objects between their sections.

\begin{proposition}[Local recognition by finite sections]
\label{hr:prop-local}
For a nondegenerate coherent~$\infty$-topos~$\mathcal Y$ the following conditions are equivalent.
\begin{enumerate}
\item The constant-object functor induces an equivalence
\[
 \mathcal F_n\xrightarrow{\sim}
          \mathcal Y^{\mathrm{coh}}_{\leq n}.
\]
\item Every $Y\in\mathcal Y^{\mathrm{coh}}_{\leq n}$ admits an
 effective epimorphism $\coprod_{a\in A}1\to Y$, where $A$ is a
 finite set.
\item Every $Y\in\mathcal Y^{\mathrm{coh}}_{\leq n}$ admits an
 effective epimorphism $cK\to Y$ for some $K\in\mathcal F_n$.
\end{enumerate}
Under these conditions \eqref{hr:eq-local-components} holds.
\end{proposition}

\begin{proof}
Choosing a point in each component of~$K\in\mathcal F_n$ gives an effective epimorphism from a finite discrete space. Applying~$c$ gives a cover of~$cK$ by finitely many sections. This proves (i)$\Rightarrow$(ii) and, by composition with a cover~$cK\to Y$, also (iii)$\Rightarrow$(ii). A finite set is itself an allowed~$K$, proving (ii)$\Rightarrow$(iii).

Assume (ii). A noninitial object in the indicated range has at least one section, since its covering sum cannot be empty. Let~$t:1\to cK$ be any section and choose representatives~$k_a$ of the components of~$K$. Pulling back the preceding cover along~$t$ gives a cover of~$1$ by the objects
\[
 E_a=1\times_{cK}1,
\]
with the two maps given by~$t$ and~$k_a$. Each~$E_a$ is coherent and~$(n-1)$-truncated. At least one is noninitial, by nondegeneracy. A section of that~$E_a$ is precisely a homotopy from~$t$ to~$k_a$. This proves~\eqref{hr:eq-local-components} and hence full faithfulness by Lemma~\ref{hr:lem-components}.

To prove (i), we show that a coherent~$k$-truncated object is constant on a~$\pi$-finite~$k$-type for~$-1\leq k\leq n$. A noninitial subterminal object in this range has a section. Its map to~$1$, being a monomorphism, is then an equivalence. This proves the assertion for~$k=-1$.

For the inductive step choose a cover~$cA=\coprod_{a\in A}1\to Y$ as in (ii) with~$Y$ coherent and~$k$-truncated, $0\leq k\leq n$. For~$a,b\in A$ the path object
\[
 R_{ab}=1\times_Y1
\]
is coherent and~$(k-1)$-truncated. By induction it is constant on a~$\pi$-finite~$(k-1)$-type. The kernel pair is the sum~$\coprod_{a,b}R_{ab}$. In particular, for~$k=0$ it is a finite sum of initial and terminal objects.

Every higher term of the \v{C}ech nerve is a finite limit of the first two terms, so lies in the essential image of~$c|_{\mathcal F_n}$. Full faithfulness now lifts the whole nerve, with its compositions and their coherences, to a groupoid object~$R_\bullet$ in~$\mathcal F_n$. Write~$S=|R_\bullet|$ in spaces. The map~$A\to S$ meets every component, and~$R_1\simeq A\times_S A$. Its fibres over~$A\times A$ are the spaces representing the~$R_{ab}$. Thus all path spaces in~$S$ are~$\pi$-finite~$(k-1)$-types and~$\pi_0S$ is finite. We have found a~$\pi$-finite~$k$-type, and preservation of realizations gives
\[
 cS\simeq|cR_\bullet|\simeq Y.
\]
\end{proof}

It is tempting to stop after the first use of the covering hypothesis, when all maps between constants are known. The following example explains why the second use, to choose~$cA\to Y$, is essential.

\begin{example}[Parameter elimination alone does not present objects]
In~$\mathcal Y=\Fun([1],\mathcal S)$, global sections evaluate an arrow at its source. Hence~$\Gamma(cK)\simeq K$ for every~$K$. Now take the coherent zero-truncated object~$(\varnothing\to *)$. A map to it from~$(K\to K)$ forces~$K=\varnothing$, and then misses the point at the target. Thus this noninitial object admits neither a section nor an effective epimorphism from a constant.
\end{example}

\section{Recognition from a finite atlas}
\label{hr:sec-atlas}

For a finite group~$G$, the regular left~$G$-set plays two roles. Maps out of it recover the underlying set of any action, and its own endomorphisms recover~$G$ with the order of multiplication reversed. A local-section atlas suggests a collection of objects with the first property. There is no hypothesis on their endomorphisms. We will see that even a map between two \emph{different} members of the atlas must be invertible.

Let~$\mathcal X$ be a bounded coherent~$\infty$-topos and put
\[
 \mathcal C=\mathcal X^{\mathrm{coh}}_{\leq n}.
\]
As in Section~\ref{sec:foundations}, the constant-object functor~$\Delta:\mathcal S\to\mathcal X$ takes~$\mathcal F_n$ into~$\mathcal C$. For~$P\in\mathcal C$ we use the identification~$\mathcal C/P=(\mathcal X/P)^{\mathrm{coh}}_{\leq n}$ of Lemma~\ref{lem:coherent-descent}.

\begin{theorem}[Recognition from finite local parameters]
\label{hr:thm-atlas}
Suppose there are finitely many noninitial objects
$P_i\in\mathcal C$, indexed by a finite set $I$, such that
\[
 P=\coprod_{i\in I}P_i\longrightarrow1
\]
is an effective epimorphism. Suppose that, for each $i$, every
$Y\in\mathcal C/P_i$ admits an effective epimorphism
\[
 \coprod_{a\in A}P_i\longrightarrow Y
 \quad\text{over }P_i,
\]
where $A$ is a finite set.
Let $\mathcal G$ be the full subcategory of $\mathcal C$ on the
objects $P_i$, and put $\mathcal M=\mathcal G^{\mathrm{op}}$.
Then all morphisms of $\mathcal G$ are equivalences, and
$\mathcal M$ is a $\pi$-finite $(n+1)$-type. The functor
\begin{equation}\label{hr:eq-recognition}
 \mathcal C\longrightarrow
 \operatorname{Fun}(\mathcal M,\mathcal F_n),
 \qquad A\longmapsto
 \bigl(i\longmapsto\operatorname{Map}_{\mathcal C}(P_i,A)\bigr)
\end{equation}
is an equivalence. Under it, $\Delta K$ corresponds to the constant
functor with value $K$.
\end{theorem}

\begin{proof}
An empty atlas forces~$0\simeq1$, so~$\mathcal C$ is terminal and~$\mathcal M$ is empty, as required. Otherwise each~$\mathcal X/P_i$ is nondegenerate. Proposition~\ref{hr:prop-local} applied in this slice gives
\begin{equation}\label{hr:eq-slice-equivalence}
 \Phi_i:\mathcal F_n\xrightarrow{\sim}\mathcal C/P_i,
 \qquad K\longmapsto P_i\times\Delta K.
\end{equation}
The inverse takes global sections in the slice. In particular a section of~$P_i\times A\to P_i$ is just a map~$P_i\to A$, so for~$A\in\mathcal C$ we have
\begin{equation}\label{hr:eq-evaluation}
 \omega_i(A):=\operatorname{Map}_{\mathcal C}(P_i,A)
 \simeq\Phi_i^{-1}(P_i\times A)
 \quad\text{lies in }\mathcal F_n.
\end{equation}

\emph{Maps between members of the atlas.}
Let~$f:P_i\to P_j$. Write~$F\in\mathcal F_n$ for the space corresponding to~$f$ regarded as an object over~$P_j$. Slicing~\eqref{hr:eq-slice-equivalence} at this object gives
\[
 \mathcal C/P_i\simeq(\mathcal C/P_j)/f
                  \simeq\mathcal F_n/F.
\]
Pullback along~$f$ carries~$\Phi_j(K)$ to~$\Phi_i(K)$ for every~$K$. Thus the functor~$F^*:\mathcal F_n\to\mathcal F_n/F$ taking~$K$ to~$F\times K\to F$ is an equivalence. Test its full faithfulness on the pair~$(1,F)$. It asserts that
\[
 F=\operatorname{Map}(1,F)\longrightarrow
   \operatorname{Map}(F,F)
\]
is an equivalence, where the displayed map sends each point to the corresponding constant map. In particular~$\id_F$ is homotopic to a constant. This forces~$F$ to be contractible, so~$f$ is terminal in~$\mathcal C/P_j$, as desired.

We now know that~$\mathcal G$ is a groupoid. It has only finitely many components, and by~\eqref{hr:eq-evaluation} each of its loop spaces is a~$\pi$-finite~$n$-type. Hence~$\mathcal M=\mathcal G^{\op}$ is a~$\pi$-finite~$(n+1)$-type.

\emph{Comparison of the covers.}
Write~$\mathcal E=\Fun(\mathcal M,\mathcal F_n)$ and call the functor in~\eqref{hr:eq-recognition}~$e$. By~\eqref{hr:eq-evaluation} its value at each index is a pullback followed by an equivalence. It follows that~$e$ preserves finite limits, finite coproducts and effective epimorphisms. For constants the units~$K\to\omega_i(\Delta K)$ of Lemma~\ref{hr:lem-components} are equivalences. They assign to a point of~$K$ the corresponding constant section on~$P_i$. As these sections pull back to one another,~$e(\Delta K)$ is the constant family~$K$.

The reason for taking the opposite groupoid is now visible. The family~$e(P_i)$ is~$\Map_{\mathcal M}(i,-)$, which corresponds under straightening to the point~$i:*\to\mathcal M$. Its total space is contractible. Slicing~$\mathcal E$ at this family gives~$\mathcal F_n$, and the composite
\begin{equation*}
 \mathcal F_n\xrightarrow{\ \Phi_i\ }\mathcal C/P_i
      \xrightarrow{\ e_{/P_i}\ }\mathcal E/e(P_i)
      \xrightarrow{\ \sim\ }\mathcal F_n
\end{equation*}
takes~$K$ to the constant family with fibre~$K$ on that contractible total space, evaluated at the identity of~$i$. The composite is naturally equivalent to the identity. It follows that~$e_{/P_i}$ is an equivalence.

\emph{Multiple intersections.}
Lemma~\ref{lem:coherent-descent} gives
\begin{equation}\label{hr:eq-cech-categories}
 \mathcal C\simeq
 \lim_{[q]\in\Delta}\mathcal C/P^{q+1}.
\end{equation}
For~$\mathcal E$ the corresponding formula is descent along~$I\to\mathcal M$, which meets every component. Indeed, the total spaces of the~$e(P)^{q+1}$ form its \v{C}ech nerve. Taking a slice at such a family amounts to taking~$\mathcal F_n$-valued families on its total space. To check the fibre condition in this assertion, compose two families with~$\pi$-finite~$n$-truncated fibres in one direction, and take fibres of maps of~$\pi$-finite~$n$-types in the other. The nerve realizes to~$\mathcal M$, and functor categories turn this colimit into a limit.

For a tuple~$\mathbf i=(i_0,\ldots,i_q)$ consider~$P_{\mathbf i}=\prod_{k=0}^q P_{i_k}$ over its first factor. Under~$\Phi_{i_0}$ it corresponds to
\begin{equation*}
 F_{\mathbf i}=\prod_{k=1}^q
       \Map_{\mathcal C}(P_{i_0},P_{i_k})\,.
\end{equation*}
Slicing the equivalence~$e_{/P_{i_0}}$ at this one object gives the desired comparison over~$P_{\mathbf i}$. Finite coproducts are disjoint and universal, so the descriptions for all tuples combine to give
\begin{equation}\label{hr:eq-overlap-categories}
 \mathcal C/P^{q+1}
 \simeq\prod_{\mathbf i}\mathcal F_n/F_{\mathbf i}
 \simeq\prod_{\mathbf i}
          \Fun(F_{\mathbf i},\mathcal F_n).
\end{equation}
Here we have used straightening over the~$\pi$-finite~$n$-type~$F_{\mathbf i}$. Choosing the first factor helped compute each slice. The comparison functor on the slice, however, is simply the one induced by~$e$. Since~$e$ preserves pullbacks, these comparisons commute coherently with all face and degeneracy functors, including those changing the first factor. In particular~$u:P_i\to P_j$ acts by precomposition from~$\omega_j(A)$ to~$\omega_i(A)$. The levelwise equivalence therefore induces~\eqref{hr:eq-recognition} on limits.
\end{proof}

\begin{corollary}[Independence of the atlas]
\label{hr:cor-atlas-independence}
If two finite families satisfy the hypotheses of
Theorem~\ref{hr:thm-atlas}, their associated groupoids are equivalent.
Both embed as full, essentially surjective subgroupoids of the
groupoid associated with their union.
\end{corollary}

\begin{proof}
Adjoin the second family~$(Q_j)$ to the first~$(P_i)$. The union satisfies the same hypotheses. By the theorem it suffices to find an arrow from each~$Q_j$ to some~$P_i$, and conversely. Pull back the first cover to~$Q_j$ and apply~$\Phi_{Q_j}^{-1}$. The result is a cover
\[
 \coprod_i\operatorname{Map}_{\mathcal C}(Q_j,P_i)
       \longrightarrow1.
\]
A point in its source is the required arrow. Interchanging the two families proves the other assertion.
\end{proof}

\subsection{The groupoid of models}
\label{hr:subsec-models}

The atlas has served to construct models~$\omega_i$. We can now remove it from the description of~$\mathcal M$ by showing that every exact model is one of these. The first issue is what an arbitrary model does to constants.

\begin{lemma}[Preservation of constants]
\label{hr:lem-constants-automatic}
Let $H:\mathcal F_n\to\mathcal F_n$ preserve finite limits,
finite coproducts, and effective epimorphisms. Then the Yoneda
transformation $\mathrm{id}_{\mathcal F_n}\to H$ is an
 equivalence, and its space of choices is contractible.
\end{lemma}

\begin{proof}
As a space-valued functor on~$\mathcal F_n$, the identity is represented by~$*$. Yoneda therefore gives
\[
 \operatorname{Nat}(\mathrm{id}_{\mathcal F_n},H)
       \simeq H(*)\simeq *.
\]
Let~$\eta$ be such a transformation. On finite discrete spaces it is an equivalence because~$H$ preserves the terminal object and finite coproducts. Choose a finite discrete cover~$A\to K$. Its image under~$H$ is still a cover, so every component of~$H(K)$ contains the image of a point of~$H(A)\simeq A$. By naturality it meets~$\eta_K(K)$.

Distinct components of~$K$ remain distinct because~$H$ carries the path space between two points to that between their images, and preserves the empty space. We have proved bijectivity on components for every~$K$. At a point~$a$ the map~$\Omega^k\eta_K$ identifies with~$\eta_{\Omega_a^kK}$ by finite-limit preservation. Applying bijectivity to the iterated loops proves the assertion on all homotopy groups, so every~$\eta$ in the displayed contractible space is an equivalence.
\end{proof}

Let~$\Mod_n(\mathcal C)$ be the full subcategory of~$\Fun(\mathcal C,\mathcal F_n)$ consisting of functors that preserve finite limits, finite coproducts and effective epimorphisms. We allow \emph{all} natural transformations as morphisms. For any model~$F$, the composite~$F\Delta$ on~$\mathcal F_n$ satisfies Lemma~\ref{hr:lem-constants-automatic}, so~$F\Delta\simeq\id_{\mathcal F_n}$ canonically.

\begin{theorem}[Recognition of all models]
\label{hr:thm-models}
Under the hypotheses of Theorem~\ref{hr:thm-atlas}, each
$\omega_i=\operatorname{Map}_{\mathcal C}(P_i,-)$ is a model,
and evaluation induces an equivalence
\[
 \mathcal M\xrightarrow{\sim}
 \operatorname{Mod}_n(\mathcal C).
\]
For every $i,j$, its map on mapping spaces is the Yoneda equivalence
\[
 \operatorname{Map}_{\mathcal M}(i,j)
 =\operatorname{Map}_{\mathcal C}(P_j,P_i)
 \simeq\operatorname{Nat}(\omega_i,\omega_j).
\]
In particular, every natural transformation between models is
an equivalence, and $\operatorname{Mod}_n(\mathcal C)$ is a
$\pi$-finite $(n+1)$-groupoid.
\end{theorem}

\begin{proof}
Each~$\omega_i$ is exact by~\eqref{hr:eq-evaluation}. Yoneda gives~$\Nat(\omega_i,\omega_j)\simeq\Map_{\mathcal C}(P_j,P_i)$, which proves full faithfulness. These transformations are invertible by Theorem~\ref{hr:thm-atlas}. To finish it suffices to find, for each model~$F$, a single point of some~$F(P_i)$ whose associated Yoneda transformation is an equivalence.

The cover supplies the point. Indeed,
\[
 F(P)=\coprod_iF(P_i)\longrightarrow1
\]
is an effective epimorphism, so we can choose~$a\in F(P_i)$ for some~$i$. This argument also rules out any model if the atlas is empty. To see why \emph{any} such point works, apply the counit of the slice equivalence to~$P_i\times A\to P_i$. It is the evaluation map over~$P_i$,
\[
 P_i\times\Delta\omega_i(A)\xrightarrow{\sim}P_i\times A.
\]
Apply~$F$ and take the fibre at~$a$. Preservation of products and Lemma~\ref{hr:lem-constants-automatic} identify the result with an equivalence
\[
 \omega_i(A)\xrightarrow{\sim}F(A).
\]
It sends~$v:P_i\to A$ to~$F(v)(a)$, which is the Yoneda transformation associated to~$a$. This proves essential surjectivity and hence invertibility of transformations between arbitrary models.
\end{proof}

\subsection{The atlas of a space}

For a family category there is a direct way to choose the atlas. The only point to check is that the families represented by points have the prescribed truncation bound.

\begin{proposition}[The converse construction]
\label{hc:prop-converse}
Let $M$ be a $\pi$-finite $(n+1)$-type and put
\[
 \mathcal X_M=\operatorname{Fun}(M,\mathcal S),
 \qquad
 \mathcal C_M=\operatorname{Fun}(M,\mathcal F_n).
\]
Then $\mathcal X_M$ is a bounded coherent $\infty$-topos and
$\mathcal C_M=(\mathcal X_M)^{\mathrm{coh}}_{\leq n}$.
Choose one point $x_i$ in each component of $M$ and let
\[
 P_i=\operatorname{Map}_M(x_i,-)\in\mathcal C_M.
\]
This finite family satisfies the hypotheses of
Theorem~\ref{hr:thm-atlas}. Its groupoid $\mathcal M$ is equivalent
to $M$, compatibly with evaluation and the constant-object functors.
\end{proposition}

\begin{proof}
Straightening gives~$\mathcal X_M\simeq\mathcal S/M$. The space~$M$ is truncated and coherent, so its slice is bounded coherent and an object of that slice is coherent precisely when its total space is coherent~\cite[Examples~3.2.8 and~3.3.5, Paragraph~3.3.7]{BGHExodromy}. For an~$n$-truncated map to~$M$ the total space is truncated. Its~$\pi$-finiteness is equivalent to that of its fibres, by finite limits in one direction and the homotopy exact sequence over each of the finitely many components in the other. This identifies~$\mathcal C_M$.

The fibre of~$x_i:*\to M$ at~$y$ is the path space~$\Map_M(x_i,y)$. These are~$\pi$-finite~$n$-types, so the point defines precisely the object~$P_i$ of~$\mathcal C_M$. The~$P_i$ cover~$1$ because the points meet every component. Slicing once more gives
\[
 \mathcal X_M/P_i\simeq\mathcal S,
 \qquad
 \mathcal C_M/P_i\simeq\mathcal F_n.
\]
Under this identification~$P_i\times\Delta K$ corresponds to~$K$, and choosing a point in each component of~$K$ gives the desired finite cover by sections.

Yoneda recovers the paths in the base with the expected variance,
\[
 \operatorname{Map}_{\mathcal C_M}(P_i,P_j)
       \simeq\operatorname{Map}_M(x_j,x_i).
\]
Since every component is represented, this identifies the opposite groupoid with~$M$. The same calculation gives~$\Map_{\mathcal C_M}(P_i,A)\simeq A(x_i)$, compatibly with constant families.
\end{proof}

The finite-limit and quotient properties of~$\pi$-finite spaces used here also admit an intrinsic description~\cite{AnelPiFinite}. Together, Theorem~\ref{hr:thm-atlas} and Proposition~\ref{hc:prop-converse} give the promised criterion. Even with finitely many points the \v{C}ech diagram in the proof still has terms in every degree. How many of them does a family require?

\section{Finite descent and sharpness}
\label{hr:sec-coherence}

To specify an action of a group on a set, one assigns permutations to the group elements and checks the multiplication law on pairs. For a map between two given actions one only checks equivariance on individual elements. These are degrees two and one of the same descent diagram. The difference of one degree persists for families of~$n$-types. It comes from passing from a mapping space to a space of objects and equivalences.

Let~$\Delta_{\leq m}\subset\Delta$ be the full subcategory on~$[0],\ldots,[m]$, and take homotopy limits throughout. The totalization bounds follow from~\cite[Lemmas~3.4.2--3.4.3]{AnelPiFinite} and~\cite[Proposition~A.1(2)]{HesselholtPstragowskiDirac}. In comparing indices, an~$r$-category there has~$(r-1)$-truncated mapping spaces. We include the argument in spaces to make the last required degree explicit.

\begin{lemma}[Finite totalization]
\label{hr:lem-finite-tot}
For a cosimplicial diagram of $n$-truncated spaces $Z^\bullet$,
restriction induces an equivalence
\[
 \lim_{\Delta} Z^\bullet
       \xrightarrow{\sim}
 \lim_{\Delta_{\leq n+1}} Z^\bullet.
\]
\end{lemma}

\begin{proof}
A point of the limit is a map from the constant point into~$Z^\bullet$. If the map is given only through degree~$m=n+1$, adjunction replaces the constant point by its left Kan extension from~$j:\Delta_{\leq m}\to\Delta$. In degree~$q$ this extension is
\[
 (\operatorname{Lan}_j *)([q])
       \simeq B(\Delta_{\leq m}/[q]).
\]
A map~$[p]\to[q]$ factors through the inclusion of its image. This gives a natural transformation from the identity of the indexing category to the retraction onto the poset of nonempty subsets of~$[q]$ of size at most~$m+1$. The nerve of this poset is the barycentric subdivision of the~$m$-skeleton of~$\Delta^q$. Completing that skeleton to a simplex only requires cells of dimensions at least~$m+1$. Hence the skeleton is~$(m-1)$-connected.

As~$m-1=n$, the map~$\operatorname{Lan}_j*\to *$ is an equivalence after objectwise~$n$-truncation. Maps into~$Z^\bullet$ only depend on that truncation of the source. We obtain
\begin{align*}
 \lim_{\Delta}Z^\bullet
 &\simeq\operatorname{Map}_{\operatorname{Fun}(\Delta,\mathcal S)}
          (*,Z^\bullet)\\
 &\simeq\operatorname{Map}_{\operatorname{Fun}(\Delta,\mathcal S)}
          (\operatorname{Lan}_j*,Z^\bullet)\\
 &\simeq\lim_{\Delta_{\leq m}}Z^\bullet.
\end{align*}
\end{proof}

The same argument applies to mapping spaces once the objects have been fixed. For the objects themselves we must allow their automorphisms to vary.

\begin{theorem}[Finite descent for objects and maps]
\label{hr:thm-finite-descent}
Let $\mathcal D^\bullet$ be a cosimplicial diagram of locally
$n$-truncated $\infty$-categories. Then
\begin{equation}\label{hr:eq-object-cutoff}
 \lim_{\Delta}\mathcal D^\bullet
       \xrightarrow{\sim}
 \lim_{\Delta_{\leq n+2}}\mathcal D^\bullet.
\end{equation}
For objects $A,B$ of the limit, their mapping space is
\begin{equation}\label{hr:eq-map-cutoff}
 \operatorname{Map}(A,B)
 \simeq\lim_{[q]\in\Delta_{\leq n+1}}
    \operatorname{Map}_{\mathcal D^q}(A_q,B_q).
\end{equation}
In particular, the reconstruction in Theorem~\ref{hr:thm-atlas}
uses \v{C}ech degrees at most $n+2$ for objects and at most
$n+1$ for maps.
\end{theorem}

\begin{proof}
For a compatible pair of objects, forming the space of arrows between them commutes with limits. Indeed, this space is the fibre over the pair of the endpoint map on the core of the arrow category. The arrows, cores and fibres all commute with limits. Lemma~\ref{hr:lem-finite-tot} applied to these~$n$-truncated fibres gives~\eqref{hr:eq-map-cutoff}.

To retain the objects, take the complete Segal nerve of each category,
\[
 N(\mathcal D)_r=
       \operatorname{Fun}([r],\mathcal D)^{\simeq}.
\]
The mapping spaces of~$\Fun([r],\mathcal D)$ are limits of mapping spaces in~$\mathcal D$, hence are~$n$-truncated. The loop space of~$N(\mathcal D)_r$ at any object consists of the equivalence components in its endomorphism space. Thus~$N(\mathcal D)_r$ is an~$(n+1)$-type. Lemma~\ref{hr:lem-finite-tot} now gives degree~$n+2$ at every~$r$. Since the complete Segal nerve preserves limits and detects equivalences, this proves~\eqref{hr:eq-object-cutoff}.
\end{proof}

\subsection{Finite simplicial presentations}

The degrees are bounded independently of the base. Finiteness of the base in the homotopy sense allows each required degree to be described using only finitely many copies of~$\mathcal F_n$.

\begin{theorem}[A finite simplicial presentation]
\label{hc:thm-simplicial}
Let $M$ be a $\pi$-finite $(n+1)$-type. Choose a Kan simplicial
set $G_\bullet$ with finite sets of simplices in every degree and
an equivalence $|G_\bullet|\simeq M$. Such a model can be chosen
to be $(n+2)$-coskeletal. Then
\begin{equation}\label{hc:eq-category}
 \operatorname{Fun}(M,\mathcal F_n)
       \simeq
 \lim_{[q]\in\Delta_{\leq n+2}}\mathcal F_n^{G_q}.
\end{equation}
For $A,B\in\operatorname{Fun}(M,\mathcal F_n)$, write
$A_q,B_q:G_q\to\mathcal F_n$ for their restrictions along the
colimit cocone. There is a natural equivalence
\begin{equation}\label{hc:eq-maps}
 \operatorname{Map}(A,B)
 \simeq
 \lim_{[q]\in\Delta_{\leq n+1}}
       \prod_{g\in G_q}
       \operatorname{Map}_{\mathcal F_n}(A_q(g),B_q(g)).
\end{equation}
\end{theorem}

\begin{proof}
Choose a degreewise finite Kan model by~\cite[Proposition~3.2.3]{AnelPiFinite}. Its~$(n+2)$-coskeleton has the same simplices through degree~$n+2$, so it preserves all homotopy groups through degree~$n+1$. To check the Kan condition, fill horns of degree at most~$n+3$ using the original model. In higher degrees the horn already contains the entire~$(n+2)$-skeleton of the simplex. Likewise every boundary~$\partial\Delta^q$ with~$q\geq n+3$ admits a filler, giving the required truncation. The skeleton of each simplex has only finitely many nondegenerate simplices, so the coskeleton is still finite in each degree.

For any model as in the statement the realization is a colimit in spaces, whence
\[
 \operatorname{Fun}(M,\mathcal F_n)
       \simeq\lim_{\Delta}\operatorname{Fun}(G_q,\mathcal F_n)
       =\lim_{\Delta}\mathcal F_n^{G_q}.
\]
The terms on the right are finite products of locally~$n$-truncated categories. Applying Theorem~\ref{hr:thm-finite-descent} to these categories gives~\eqref{hc:eq-category}, and applying its mapping-space formula to the indicated restrictions gives~\eqref{hc:eq-maps}.
\end{proof}

The first few cases illustrate the shift in the two bounds.
\begin{center}
\begin{tabular}{llll}
\toprule
Family level & Model-space bound & Maps through & Objects through\\
\midrule
$n=0$ & $1$-type & degree $1$ & degree $2$\\
$n=1$ & $2$-type & degree $2$ & degree $3$\\
$n=2$ & $3$-type & degree $3$ & degree $4$\\
$n$ & $(n+1)$-type & degree $n+1$ & degree $n+2$\\
\bottomrule
\end{tabular}
\end{center}
Finiteness here refers to the degrees used and to the sets~$G_q$ in those degrees. The nerve of~$\Delta_{\leq m}$ can have infinitely many nondegenerate simplices even though the category has finitely many arrows. Nor is there any uniform bound on the orders of the homotopy groups of the fibres.

\subsection{The last cocycle condition}

One can see what goes wrong a degree too early in a cochain complex. A top cochain on a skeleton is automatically a cocycle there. Its coboundary on the next skeleton can carry all the information.

\begin{proposition}[Sharpness of the coherence degrees]
\label{hr:prop-cutoff-sharp}
For every $n\geq0$, the degree $n+1$ in
Lemma~\ref{hr:lem-finite-tot} cannot be replaced by $n$, even
for cosimplicial $\pi$-finite $n$-types. The degree $n+2$ in
\eqref{hr:eq-object-cutoff} cannot be replaced by $n+1$, even
for cosimplicial $\pi$-finite $\infty$-groupoids.
\end{proposition}

\begin{proof}
Take~$G=C_2=\{1,g\}$ and~$A=\mathbb F_3$. To arrange that the last differential is invertible and the preceding one zero, choose the action
\[
 ga=\varepsilon a,\qquad \varepsilon=(-1)^{n+1}.
\]
Consider the group-cochain cosimplicial space
\[
 Z^q=K(A,n)^{G^q}.
\]
The action twists the first coface. The totalization computes~$K(A,n)^{hG}$. There is only one possibly nonzero entry of a normalized cochain in any degree, its value on~$(g,\ldots,g)$. All internal faces contribute zero since~$g^2=1$. The first and last faces give the differential
\[
 d^q=\varepsilon+(-1)^{q+1}.
\]
For~$n>0$ we thus have~$d^{n-1}=0$ and~$d^n=2\varepsilon\in\mathbb F_3^\times$.

Normalize first in the simplicial direction, where each copy of~$K(A,n)$ contributes just~$A$ in homological degree~$n$. Cosimplicial normalization gives a single row, the normalized cochains~$C^q(G,A)$ in total degrees~$n-q$. Through degree~$n$ the component group is~$C^n/\im d^{n-1}$. In the full totalization one must replace~$C^n$ by~$\ker d^n$. Thus
\[
 \pi_0\operatorname{Tot}_n Z^\bullet\cong\mathbb F_3,
 \qquad
 \pi_0\operatorname{Tot} Z^\bullet
       \cong H^n(G,A)=0.
\]
For~$n=0$ the same conclusion follows by comparing the set~$A$ with the fixed points of the sign action.

Replace~$n$ by~$n+1$ in this construction and regard each space as an~$\infty$-groupoid. Its mapping spaces are~$n$-types. The limit through degree~$n+1$ has three components and the full limit has one, proving the categorical assertion.
\end{proof}

\subsection{Sharpness for finite homotopy actions}
\label{hs:sec-finite-actions}

The preceding diagram had a coefficient action built into its first coface. In a presentation of the form~\eqref{hc:eq-category}, all the functors are just restrictions along maps of finite sets. Can the same failure occur there? Keep~$G=C_2=\{1,g\}$ and take
\[
 \mathcal D^q=\mathcal F_n^{G^q},\qquad
 \mathcal D_{\leq m}=\lim_{\Delta_{\leq m}}\mathcal D^\bullet.
\]
The transition functors are pullbacks along the nerve of~$G$. Write~$R_m$ for restriction from~$\lim_\Delta\mathcal D^\bullet\simeq\Fun(BG,\mathcal F_n)$ to~$\mathcal D_{\leq m}$.

\begin{proposition}[Sharpness within finite homotopy actions]
\label{hs:prop-sharp-actions}
For every $n\geq0$, the functor $R_n$ is not full on homotopy
categories. The functor $R_{n+1}$ is not essentially surjective.
Consequently neither the mapping cutoff $n+1$ nor the object
cutoff $n+2$ can be decreased, even for the diagrams
$\mathcal F_n^{C_2^q}$.
\end{proposition}

\begin{proof}
We will obtain the coefficient action by choosing the families. For maps this amounts to prescribing a local system. For objects the action arises from the automorphisms of a fibre, and one must check that changing its identification does not remove the obstruction.

Let~$B_m=|\sk_m B_\bullet G|$ be the realization of the~$m$-skeleton of the nerve of~$G$. For any space~$T$,
\begin{equation}\label{hs:eq-skeleton}
 \lim_{\Delta_{\leq m}}T^{G^q}
       \simeq\operatorname{Map}(B_m,T).
\end{equation}
Indeed, represent~$T$ by a Kan complex. The matching maps of~$T^{G^q}$ restrict to the degenerate simplices of~$B_qG$. These are projections of products of Kan complexes, so the diagram is Reedy fibrant. Its partial totalization computes the indicated limit. By the end--coend adjunction that totalization is the mapping space out of the realized skeleton, proving~\eqref{hs:eq-skeleton}.

The formula identifies~$B_m$ as the colimit in spaces of the restricted simplicial diagram. The inclusion of spaces into~$\operatorname{Cat}_\infty$ is left adjoint to the core, hence preserves colimits. We conclude that~$\mathcal D_{\leq m}\simeq\Fun(B_m,\mathcal F_n)$. In particular,
\begin{equation}\label{hs:eq-core}
 (\mathcal D_{\leq m})^{\simeq}
       \simeq\operatorname{Map}(B_m,\mathcal F_n^{\simeq}).
\end{equation}
There is one nondegenerate bar simplex in each degree. With~$A=\mathbb F_3$ and~$g$ acting by~$\varepsilon\in\{1,-1\}$, the cellular differential for these simplices is the normalized differential of Proposition~\ref{hr:prop-cutoff-sharp},
\begin{equation}\label{hs:eq-differential}
 d^q a=\bigl(\varepsilon+(-1)^{q+1}\bigr)a.
\end{equation}
The passage to~$B_m$ deletes the outgoing differential in degree~$m$.

\emph{A partial map between two actions.}
Take~$U$ terminal and~$V$ the local system with fibre~$K(A,n)$ and strict linear action~$\varepsilon=(-1)^{n+1}$. Both are defined over all of~$BG$. A map~$U\to V$ over~$B_m$ is a section of the restricted bundle. Its cosimplicial description is precisely~$K(A,n)^{G^q}$ with twisted first coface. For~$n\geq1$ the vanishing of~$d^{n-1}$ in~\eqref{hs:eq-differential} gives
\[
 \pi_0\operatorname{Map}_{\mathcal D_{\leq n}}(R_nU,R_nV)
      \cong H^n(B_n;A_\varepsilon)\cong A.
\]
Over~$BG$ the next differential~$d^n=2\varepsilon$ is invertible. Hence
\[
 \pi_0\operatorname{Map}_{\operatorname{Fun}(BG,\mathcal F_n)}(U,V)
       \cong H^n(BG;A_\varepsilon)=0.
\]
Only the zero class extends. For~$n=0$ restriction similarly includes the sign-fixed set~$\{0\}$ into~$A$. In every case~$R_n$ misses two homotopy classes of maps.

\emph{A partial object with prescribed action on its homotopy group.}
Let~$n\geq1$ and set~$r=n+1$. We seek an object with fibre~$K=K(A,n)$. Its classifying map lands in the component~$B\Aut(K)$ of~$\mathcal F_n^\simeq$. To determine that component, use the affine description
\begin{equation}\label{hs:eq-affine}
 \operatorname{Aut}(K(A,n))
       \simeq K(A,n)\rtimes\operatorname{Aut}(A).
\end{equation}
For a simplicial abelian model of~$K$, translations and linear automorphisms act by self-equivalences, compatibly with composition. Subtracting the value at zero reduces the comparison to pointed maps. Their components are~$\widetilde H^n(K;A)=\Hom(A,A)$ by Hurewicz and universal coefficients. Their positive homotopy groups vanish, since~$\widetilde H^{n-j}(K;A)=0$ for~$1\leq j\leq n$ and the mapping space is~$n$-truncated. The pointed self-equivalences therefore form a discrete group up to equivalence, namely~$\Aut(A)$. This proves~\eqref{hs:eq-affine}.

Delooping and using~$\Aut(A)=C_2$ gives a split fibration
\begin{equation}\label{hs:eq-band-fibration}
 K(A,r)\longrightarrow
 E:=B\operatorname{Aut}(K)
       \simeq K(A,r)\mathbin{\!//\!}C_2
 \xrightarrow{p}BC_2.
\end{equation}
Here~$//$ denotes the homotopy quotient and the zero of~$K(A,r)$ supplies the splitting. The projection to~$BC_2$ records the action on~$A=\pi_n(K)$. We call this part of the classifying map the \emph{band}.

Choose the homomorphism~$\rho:G\to C_2$ with~$\rho(g)=\varepsilon=(-1)^{r+1}=(-1)^{n+2}$ and write~$b_m:B_m\to BC_2$ for its restriction. A lift of~$b_m$ is a section of the associated~$K(A,r)$-bundle, so
\begin{equation}\label{hs:eq-banded-classes}
 \pi_0\operatorname{Map}_{/BC_2}(b_m,E)
       \cong H^r(B_m;A_\varepsilon).
\end{equation}
Indeed, relative to the zero section, choices on the~$r$-cells are cochains, changes of homotopy on the~$(r-1)$-cells add coboundaries, and the~$(r+1)$-cells impose the cocycle condition. The fibre has no further homotopy groups. Our change of sign from the mapping calculation places the invertible differential one step later. By~\eqref{hs:eq-differential},
\[
 d^{r-1}=0,\qquad d^r=2\varepsilon\in\mathbb F_3^\times.
\]
Thus the banded partial objects on~$B_r$ have component set~$A$. Only zero extends to~$B_{r+1}$ with the given band.

\emph{Forgetting the identification.}
An object in~$\mathcal D_{\leq r}$ does not come with an identification of its band with~$b_r$. Could a change of identification turn a nonzero class into one that extends? For~$m\geq2$, the inclusion~$B_m\to BG$ induces an isomorphism on fundamental groups. The target~$BC_2$ is a~$1$-type, so maps to it are classified by homomorphisms~$G\to C_2$ and conjugacies. In particular,
\[
 \operatorname{Map}(B_m,BC_2)_{b_m}\simeq BC_2.
\]
The loop group here is the centralizer~$C_{C_2}(\rho(G))=C_2$. In~\eqref{hs:eq-band-fibration} its element~$h$ acts on each fibre by the coefficient automorphism~$a\mapsto ha$. Multiplication by~$h$ on cochains commutes with~\eqref{hs:eq-differential} and fixes zero.

Two components of a fibre become connected in the total space precisely when transport along a loop in the base relates them. Thus the unbanded classes over the component of~$b_m$ are
\begin{equation}\label{hs:eq-gauge-orbits}
 H^r(B_m;A_\varepsilon)/C_2.
\end{equation}
Restriction from~$B_{r+1}$ to~$B_r$ takes values in the orbit~$\{0\}$ and misses~$\{1,-1\}$. No other component of bands can contribute, since for~$r\geq2$ restriction is already a bijection on band components. By~\eqref{hs:eq-core} the resulting object is outside the essential image of~$R_{n+1}$.

\emph{The set case.}
When~$n=0$ we have~$r=1$ and~$\pi_1(B_1)=\mathbb Z$. On the three-element set~$K=A$ the affine permutations form all of~$S_3=A\rtimes C_2$. Choose the map
\[
 B_1\simeq S^1\longrightarrow BS_3
\]
sending the generator to the translation~$x\mapsto x+1$. Its band is trivial, as prescribed by~$\varepsilon=(-1)^{r+1}=1$. The two-cell requires the square of this permutation to be the identity. Our translation has order three, and so does every conjugate. In fact conjugation by a translation fixes it and conjugation by the linear involution changes~$1$ to~$-1$. Neither choice extends.
\end{proof}

\begin{remark}
The two failures have different meanings. In degree~$n$ there is a map that fails to extend even between two objects already defined over~$BG$. In degree~$n+1$ there is an object that fails to extend even up to equivalence. Both occur for the same presentation~$G^q$ of~$BC_2$.
\end{remark}

\section{A finite comparison criterion}
\label{sec:comparison}

Suppose we are given a comparison functor~$e$ before we have found an atlas. To show that a map between two objects in the image comes from the source, it may be possible to lift its homotopy class. What would it take to lift homotopies as well? If~$e$ preserves finite limits and detects equivalences, the same test on homotopy classes already suffices.

\subsection{From components to mapping spaces}

We give the argument for the left exact criterion of \cite[Lemma~13.3]{GambinoHenrySattlerSzumilo}, including the use of conservativity to obtain faithfulness. The point is to represent based loops by objects in a slice. There is a small difficulty with this argument. Taking components need not commute with taking a homotopy fibre. For the particular fibres that occur here, composition gives a trivialization.

\begin{lemma}[Components of the space of sections]\label{lem:section-components}
Let $p:E\to A$ be a morphism in an $\infty$-category $\mathcal C$.
Write
\[
 \operatorname{Sec}_{\mathcal C}(p)
 :=\operatorname{Map}_{\mathcal C_{/A}}(\operatorname{id}_A,p).
\]
Forgetting the specified homotopy $ps\simeq\operatorname{id}_A$
induces a natural bijection
\[
 \pi_0\operatorname{Sec}_{\mathcal C}(p)
 \;\xrightarrow{\ \sim\ }\;
 \bigl\{[s]\in\operatorname{Hom}_{h\mathcal C}(A,E)
          :[p][s]=[\operatorname{id}_A]\bigr\}.
\]
\end{lemma}

\begin{proof}
The fibre of postcomposition by~$p$ over~$\operatorname{id}_A$ is the space of sections. Enlarge the base point to the space $G=\operatorname{Aut}_{\mathcal C}(A)$ of all equivalences and form
\[
 T=\operatorname{Map}_{\mathcal C}(A,E)
       \mathbin{\times}_{\operatorname{Map}_{\mathcal C}(A,A)}G.
\]
A section can be transported to the fibre over any~$g$ by precomposition. This gives the map over~$G$
\[
 \operatorname{Sec}_{\mathcal C}(p)\times G\longrightarrow T,
 \qquad (s,g)\longmapsto s\circ g,
\]
where the path from $p(sg)$ to~$g$ is obtained from the path $ps\simeq\operatorname{id}_A$. On each fibre precomposition by~$g^{-1}$ gives an inverse. Thus $T$ is a product over~$G$.

Now $G$ is a union of components in the endomorphism space, so $T$ too is a union of components in $\operatorname{Map}_{\mathcal C}(A,E)$. The set in the statement is the fibre of $\pi_0T\to\pi_0G$ at $[\operatorname{id}_A]$. By the product description this is precisely $\pi_0\operatorname{Sec}_{\mathcal C}(p)$.
\end{proof}

\begin{lemma}[Passing to slices]\label{lem:homotopy-full-faithful-slices}
Let $\mathcal C,\mathcal D$ admit pullbacks. Suppose that $F:\mathcal C\to\mathcal D$ preserves them and
$hF:h\mathcal C\to h\mathcal D$ is fully faithful.
Then, for every $B\in\mathcal C$, the induced functor
\[
 h(F_{/B}):h(\mathcal C_{/B})\longrightarrow h(\mathcal D_{/F B})
\]
is fully faithful.
\end{lemma}

\begin{proof}
Pull $e:E\to B$ back along $a:A\to B$. The universal property of the pullback gives
\[
 \operatorname{Map}_{\mathcal C_{/B}}(a,e)
 \simeq
 \operatorname{Sec}_{\mathcal C}(A\times_B E\to A).
\]
Since $F$ preserves this pullback, Lemma~\ref{lem:section-components} reduces the comparison on components to the equation defining a section in the homotopy category. Full faithfulness of~$hF$ identifies both the possible maps and the equation on them.
\end{proof}

\begin{proposition}[Left exact full-faithfulness criterion]
\label{prop:lex-full-faithfulness}
Let $F:\mathcal C\to\mathcal D$ preserve finite limits, where
$\mathcal C$ and $\mathcal D$ are $\infty$-categories with finite limits.
The following conditions are equivalent.
\begin{enumerate}
\item $F$ is fully faithful.
\item $hF$ is fully faithful.
\item $F$ is conservative and $hF$ is full.
\end{enumerate}
In particular, in (iii) no independent lifting or injectivity assumption
on positive homotopy groups is required.
\end{proposition}

\begin{proof}
The implications (i)$\Rightarrow$(ii)$\Rightarrow$(iii) require no limits. Assume~(iii) and suppose $f,g:A\to B$ become homotopic under~$F$. We can encode the missing homotopy by a section of the equalizer
\[
 p:E:=A\mathbin{\times}_{B\times B} B\longrightarrow A,
\]
formed with $(f,g)$ and the diagonal. Since $F$ preserves this square, a homotopy $Ff\simeq Fg$ determines a section $t$ of~$Fp$. Fullness gives a map $s:A\to E$ with $Fs\simeq t$. We have no reason yet to conclude that $ps$ is homotopic to the identity. But $F(ps)$ is, so conservativity makes $ps$ invertible. Now $s(ps)^{-1}$ is a section of~$p$. This gives $f\simeq g$ and proves~(ii).

Assume~(ii). To compare the homotopy groups at $f:A\to B$, regard $f$ as a section $\sigma_f=(\operatorname{id}_A,f)$ of $Q=(A\times B\to A)$. In $\mathcal C_{/A}$ this is a pointing of~$Q$ by the terminal object $1_A=\operatorname{id}_A$. Form $1_A\times_Q1_A$ with both maps equal to~$\sigma_f$, point it by the diagonal, and repeat. Mapping out of~$1_A$ preserves each pullback, so for $k\geq1$ we obtain
\[
 \operatorname{Map}_{\mathcal C_{/A}}
       (1_A,\Omega_{\sigma_f}^{k}Q)
 \simeq
 \Omega_f^{k}\operatorname{Map}_{\mathcal C}(A,B).
\]
The same pullbacks in the target compute the loops at~$Ff$. By Lemma~\ref{lem:homotopy-full-faithful-slices}, $F_{/A}$ induces bijections on components of its mapping spaces. Applied to the left side, this gives
\[
 \pi_k(\operatorname{Map}_{\mathcal C}(A,B),f)
 \xrightarrow{\ \sim\ }
 \pi_k(\operatorname{Map}_{\mathcal D}(FA,FB),Ff)
 \qquad(k\ge1).
\]
Together with the bijection on components in~(ii), these isomorphisms at every basepoint prove~(i).
\end{proof}

\subsection{Effective presentations at a finite descent stage}

Let $\X$ and $\Z$ be bounded coherent $\infty$-topoi and put
\[
 \C=\X^{\coh}_{\leq n},\qquad
 \D=\Z^{\coh}_{\leq n}.
\]
Suppose a cosimplicial diagram $\D^\bullet$ of locally $n$-truncated categories presents $\D$, so that
\[
 \D\simeq\lim_\Delta\D^\bullet.
\]
Denote the components of $e:\C\to\D$ by~$e_q$. We need only a finite part of the presentation to test fullness. For $A,B\in\C$ put
\begin{equation}\label{eq:finite-semantic-map}
 T_{A,B}=\lim_{[q]\in\Delta_{\leq n+1}}
       \Map_{\D^q}(e_qA,e_qB).
\end{equation}
The identifications in the cone for~$e$ specify the transition maps in this limit. In particular, the test below takes components \emph{after} forming the limit.

\begin{theorem}[Finite comparison by maps and presentations]
\label{thm:finite-comparison}
Assume that $e$ preserves finite limits, finite coproducts, and
effective epimorphisms, and is conservative. Suppose that the following conditions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For all $A,B\in\C$, the natural map
\[
 \pi_0\Map_\C(A,B)\longrightarrow\pi_0T_{A,B}
\]
is surjective.
\item Every $Y\in\D$ has an effective epimorphism $eU\to Y$
with $U\in\C$, whose kernel-pair object is equivalent to $eV$
for some $V\in\C$.
\end{enumerate}
Then $e$ is an equivalence. The semantic target can be computed
through degree $n+2$, and the mapping test \textup{(i)} uses only
degrees through $n+1$.
\end{theorem}

\begin{proof}
By Theorem~\ref{hr:thm-finite-descent} the entire target is determined through degree~$n+2$, and $T_{A,B}\simeq\Map_\D(eA,eB)$. Thus~(i) gives fullness of~$he$. Proposition~\ref{prop:lex-full-faithfulness} applies since $e$ is conservative and left exact.

We can now use~(ii). Choose $eU\to Y$ as there. Apart from $eU$ and its kernel pair $eV$, no further objects have to be lifted separately. Indeed every term of the \v{C}ech nerve is an iterated pullback of copies of~$eV$ over~$eU$. These pullbacks belong to the essential image, which is a full subcategory by the first part of the proof. The whole diagram therefore lifts, including its coherences. The resulting simplicial object $R_\bullet$ is a groupoid object since $e$ preserves and reflects the defining pullbacks.

There is still a truncation condition on the quotient. The arrow $eV\to eU\times eU$ is a base change of the diagonal of~$Y$, hence is $(n-1)$-truncated. Since $e$ preserves iterated diagonals and reflects equivalences, $R_1\to R_0\times R_0$ is also $(n-1)$-truncated. Lemma~\ref{lem:efficient-quotient} now supplies the effective quotient $Q\in\C$. Its covering map $U\to Q$ remains an effective epimorphism under~$e$, and its \v{C}ech nerve goes to the nerve of $eU\to Y$. Uniqueness of the quotient gives $eQ\simeq Y$.
\end{proof}

In~(ii) we specified the kernel pair as an object. Even its two projections were recovered using~(i). This distinction matters already for sets.

\begin{example}[Conservativity does not supply the mapping test]
Let $H$ be a nontrivial finite group. Forgetting the action on a finite $H$-set preserves finite limits, finite coproducts and effective epimorphisms, and detects isomorphisms. Every finite set occurs, for instance with the trivial action. Yet no choice of an element of the regular $H$-set gives a map of $H$-sets from the terminal object. Thus~(i) fails at $n=0$.
\end{example}

\section{The homotopy type detected by finite models}
\label{sec:detected-type}

How much of a space can one recover from families of $n$-types on it? For a $\pi$-finite space~$X$ put
\[
 \mathcal L_n(X)=\Fun(X,\Fn).
\]
The objects are families whose homotopy fibres are $\pi$-finite $n$-types. There is no such bound on the total space, as the terminal family $X\to X$ shows. The relevant bound on the \emph{base} is one degree higher than the bound on the fibres.

\begin{lemma}[Dependence on the base truncation]
\label{lem:base-truncation}
For any space $X$, the truncation map induces an equivalence
\[
 \Fun(\tau_{\leq n+1}X,\Fn)
       \xrightarrow{\sim}\Fun(X,\Fn).
\]
More generally, the same assertion holds with $\Fn$ replaced by
any locally $n$-truncated $\infty$-category.
\end{lemma}

\begin{proof}
A family with values in~$\mathcal E$ takes paths to equivalences. To do the same calculation for maps of families and their compositions, use strings of $r$ arrows in~$\mathcal E$. By adjunction the $r$th space of the complete Segal nerve of $\Fun(X,\mathcal E)$ is
\[
 \Map\bigl(X,\Fun([r],\mathcal E)^\simeq\bigr).
\]
Here we have used that $X$ is a groupoid. The category of strings is locally $n$-truncated, since its mapping spaces are limits of $n$-types. Its core is consequently an $(n+1)$-type. Replacing $X$ by $\tau_{\leq n+1}X$ thus gives an equivalence in every degree of the nerve.
\end{proof}

To see that no more of the base is lost, one can first take the target of a functor to be~$\Fn$. The general target then amounts to a family of these functors.

\begin{theorem}[Finite higher Galois duality]
\label{thm:finite-duality}
Let $X,Y$ be $\pi$-finite $(n+1)$-types. Pullback gives an
equivalence
\begin{equation}\label{eq:finite-duality}
 \Map(Y,X)\xrightarrow{\sim}
 \Fun^{\mathrm{lex},\amalg,\mathrm{epi}}
       \bigl(\mathcal L_n(X),\mathcal L_n(Y)\bigr).
\end{equation}
The right side is the full category of functors preserving finite
limits, finite coproducts, and effective epimorphisms, with all
natural transformations. In particular, it is a groupoid.
\end{theorem}

\begin{proof}
Apply Proposition~\ref{hc:prop-converse} to obtain the point atlas of $\mathcal L_n(X)$. The identification of evaluations in Theorem~\ref{hr:thm-models} gives
\[
 \Fun^{\mathrm{lex},\amalg,\mathrm{epi}}
      \bigl(\mathcal L_n(X),\Fn\bigr)\simeq X.
\]
For a functor with values in $\mathcal L_n(Y)$ all three preservation conditions can be tested at each $y\in Y$. The corresponding functor categories are full, so exponential adjunction also identifies all their transformations. We find
\begin{align*}
 \Fun^{\mathrm{lex},\amalg,\mathrm{epi}}
      \bigl(\mathcal L_n(X),\Fun(Y,\Fn)\bigr)
 &\simeq
 \Fun\bigl(Y,
    \Fun^{\mathrm{lex},\amalg,\mathrm{epi}}
       (\mathcal L_n(X),\Fn)\bigr)\\
 &\simeq\Fun(Y,X).
\end{align*}
Since $X$ is a space, the last term is $\Map(Y,X)$. The inverse construction assigns to $f:Y\to X$ the models $y\mapsto\omega_{f(y)}$. On a family $A$ this has value $A(f(y))$ at~$y$, as required for pullback.
\end{proof}

\begin{corollary}[Exact detection of the visible homotopy type]
\label{cor:truncation-recognition}
For a map $f:Y\to X$ between $\pi$-finite spaces, the following
conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $f^*:\mathcal L_n(X)\to\mathcal L_n(Y)$ is an equivalence.
\item $\tau_{\leq n+1}f$ is an equivalence.
\end{enumerate}
Moreover, for every $\pi$-finite $X$,
\[
 \Mod_n(\mathcal L_n(X))\simeq\tau_{\leq n+1}X.
\]
\end{corollary}

\begin{proof}
Replace the two spaces by their $(n+1)$-truncations using Lemma~\ref{lem:base-truncation}. The model formula is then Theorem~\ref{hr:thm-models}. It is natural in the base, since precomposition with~$f^*$ carries evaluation at~$y$ to evaluation at~$f(y)$. If $f^*$ is an equivalence, so is $\tau_{\leq n+1}f$. Conversely an equivalence of these truncations induces an equivalence on families by the lemma.
\end{proof}

\begin{remark}[The ambient topos need not be recovered]
Let $K=K(A,n+2)$ for a nonzero finite abelian group~$A$, and take $\mathcal X=\Fun(K,\mathcal S)$. By Lemma~\ref{lem:base-truncation}, $\mathcal X^{\coh}_{\leq n}\simeq\mathcal F_n$. The singleton atlas $P=1$ recovers a point. The actual point object $*\to K$ in the ambient topos has fibre $K(A,n+1)$, outside the available range.

One can distinguish $\mathcal X$ from $\mathcal S$ intrinsically by taking sections of a constant object. In $\mathcal X$ the space $\Gamma_{\mathcal X}\Delta K\simeq\Map(K,K)$ has the zero and identity maps in different components, whereas $\Gamma_{\mathcal S}\Delta K\simeq K$ is connected.
\end{remark}

There are two ways to lose information here. Restricting the fibres to $n$-types discards the homotopy of the base above degree~$n+1$. Passing from the resulting models to their isomorphism classes can discard information even \emph{in} degree~$n+1$. To see where that information resides, it is useful to examine the object representing evaluation at a point.

\section{Higher families and truncation}
\label{hx:section-em}

Let $A$ be a nonzero finite abelian group and let $r\geq1$. Consider the base point $x$ of $K(A,r+1)$. Its loop space is $K(A,r)$, so to include the family $*\xrightarrow{x}K(A,r+1)$ we must allow fibres of degree~$r$. We will see that this is just the degree at which nonconstant families first appear.

It will be convenient to vary the bound on the fibres while keeping the base fixed. For a $\pi$-finite space~$X$ write
\[
 \mathcal C_X=(\mathcal S_\pi)_{/X},\qquad
 \mathcal L_m(X)=\operatorname{Fun}
       (X,\mathcal S_{\pi,\leq m}),\qquad m\geq0.
\]
We can regard $\mathcal L_m(X)$ as a full subcategory of $\mathcal C_X$ by imposing the single condition that the fibres be $m$-truncated. The following observation explains why finiteness poses no additional restriction.

\begin{lemma}\label{hx:finite-fibres}
If $X$ is $\pi$-finite, a map $E\to X$ has $\pi$-finite homotopy
fibres if and only if $E$ is $\pi$-finite. Consequently
\[
 \mathcal C_X\simeq\operatorname{Fun}(X,\mathcal S_\pi).
\]
\end{lemma}

\begin{proof}
Suppose first that $E$ is $\pi$-finite. The homotopy exact sequence at a point $x\in X$ gives finiteness and eventual vanishing of the positive homotopy groups of the fibre. Over each component of $E$ meeting this fibre the possible components of the fibre form one orbit of the finite group $\pi_1(X,x)$. There are therefore only finitely many of them.

Conversely, take one fibre in each component of $X$. Their component sets together surject onto $\pi_0E$. There are finitely many such fibres, hence a common truncation bound for them. The exact sequence again gives finiteness and eventual vanishing, now for the homotopy groups of~$E$. The classification of families over a space by functors out of it thus restricts to the asserted equivalence.
\end{proof}

The distinction between these categories is important for quotients. In the bounded coherent part $\mathcal C_X$ of $\mathcal S_{/X}$ one can still form a quotient that raises the truncation degree. In $\mathcal L_m(X)$ the same quotient may fall outside the prescribed range.

\begin{theorem}[Sharpness of the family truncation bound]
\label{hx:sharp-family-bound}
Let $A$ be a nonzero finite abelian group, let $r\geq1$, and set
$X=K(A,r+1)$, with its standard base point $x$. Then the following
statements hold.
\begin{enumerate}
\item For $0\leq m\leq r-1$, evaluation at $x$ induces an equivalence
\[
 \mathcal L_m(X)\xrightarrow{\sim}\mathcal S_{\pi,\leq m}.
\]
An inverse sends a space to its constant family.
\item The point object $P_x=(*\xrightarrow{x}X)$ belongs to
$\mathcal L_r(X)$ and is not a constant family.
\item Its endomorphism space in the slice is
\[
 \operatorname{Map}_{\mathcal C_X}(P_x,P_x)
       \simeq\Omega_xX\simeq K(A,r).
\]
Every endomorphism in this space is an equivalence.
\end{enumerate}
\end{theorem}

\begin{proof}
First suppose $m<r$. We can make the equivalence of Lemma~\ref{lem:base-truncation} explicit. A family on the connected base $X$ with typical fibre~$F$ is classified by a map to the component $B\operatorname{Aut}(F)$ in the core of $\mathcal S_{\pi,\leq m}$. Its loop space is $m$-truncated. Since $X$ is $r$-connected and $m+1\leq r$, evaluation gives
\[
 \operatorname{Map}(X,B\operatorname{Aut}(F))
       \simeq B\operatorname{Aut}(F).
\]
Thus each family is equivalent to a constant one. For two constant families, the formula
\[
 \operatorname{Map}_{\mathcal L_m(X)}(F_X,G_X)
   \simeq\operatorname{Map}
       \bigl(X,\operatorname{Map}(F,G)\bigr)
\]
shows that evaluation also identifies mapping spaces, since $\operatorname{Map}(F,G)$ is $m$-truncated.

Now take $m=r$. The fibre of $P_x$ at $x$ is $\Omega_xX\simeq K(A,r)$, so $P_x$ belongs to $\mathcal L_r(X)$. A constant family with this fibre has a section. A section of $P_x$ would give a contraction of $X$, impossible for $A\ne0$.

Finally, mapping from $P_x$ to a family over $X$ evaluates that family at $x$. Applied to $P_x$ itself this gives $\Omega_xX$. Every such endomorphism is an equivalence since it is an equivalence on total spaces.
\end{proof}

For $r=1$ we have, even for $A=0$,
\[
 \mathcal L_0(K(A,2))\simeq\mathbf{FinSet}.
\]
The fundamental groupoid of $K(A,2)$ is equivalent to a point. Passing to groupoid-valued families gives us $P_x$, whose self-equivalence space is $BA$. Even here its set of components is a singleton. It is the loops at the identity that give back~$A$.

\begin{corollary}\label{hx:ordinary-models}
For every finite abelian $A$, the zero-truncated part of
$\mathcal C_{K(A,2)}$ is $\mathbf{FinSet}$, and its groupoid
of set-valued models preserving finite limits, finite coproducts,
and effective epimorphisms, with natural isomorphisms as arrows,
is terminal.
These data are independent of $A$, while the point object's
higher self-equivalence space is $BA$.
\end{corollary}

\begin{proof}
For $A\ne0$ the family calculation is Theorem~\ref{hx:sharp-family-bound}. For $A=0$ it is evaluation on a point. Now let $M:\mathbf{FinSet}\to\mathbf{Set}$ be such a model. The point maps of a finite set $S$ exhibit it as a coproduct of copies of the singleton. Since $M$ preserves this coproduct and the terminal object, those same point maps give a canonical bijection $S\to M(S)$, natural in~$S$. Every automorphism of~$M$ fixes each of these points, hence is the identity.
\end{proof}

\subsection{The point as a higher torsor}

The object $P_x$ is one member of a family that can be calculated without choosing a simplicial presentation. Fix a finite abelian group~$B$. A principal $K(B,r)$-bundle on $X$ is classified by a map to the delooping $K(B,r+1)$. We retain the group and its action in taking equivalences of bundles. In degree $r=1$ this amounts to considering gerbes with fixed constant abelian band~$B$.

\begin{proposition}\label{hx:em-torsors}
Let $A,B$ be finite abelian groups and let $r\geq1$. The moduli
space of principal $K(B,r)$-bundles over $K(A,r+1)$ is
\[
 \operatorname{Map}(K(A,r+1),K(B,r+1))
 \simeq\operatorname{Hom}(A,B)\times K(B,r+1).
\]
In particular, its equivalence classes are naturally indexed by
homomorphisms $\alpha:A\to B$. The family corresponding to
$\alpha$ can be represented by
\[
 E_\alpha=\operatorname{hofib}\bigl(K(\alpha,r+1)\bigr)
       \longrightarrow K(A,r+1).
\]
Its total space is connected and $\pi$-finite, with
\[
 \pi_{r+1}(E_\alpha)\cong\ker\alpha,
 \qquad
 \pi_r(E_\alpha)\cong\operatorname{coker}\alpha,
\]
and with all other positive-degree homotopy groups zero.
The family has a section exactly when $\alpha=0$.
\end{proposition}

\begin{proof}
We first fix the value at the base point. By cohomological representability and Hurewicz,
\[
 [K(A,r+1),K(B,r+1)]_*
   =H^{r+1}(K(A,r+1);B)
   \cong\operatorname{Hom}(A,B).
\]
Indeed $H_{r+1}(K(A,r+1);\mathbb Z)=A$ and $H_r(K(A,r+1);\mathbb Z)=0$, so the universal coefficient sequence contributes no extension term. The positive homotopy groups of the pointed mapping space are reduced cohomology groups in degrees below $r+1$, hence vanish by connectivity. Thus the pointed space is discrete up to equivalence. To pass to unpointed maps, subtract the value at the base point and record it separately. Addition in $K(B,r+1)$ inverts this operation, giving the asserted product.

Pulling back the path fibration along $K(\alpha,r+1)$ gives $E_\alpha$. Both base and fibre $K(B,r)$ are connected, and the only possibly nonzero positive groups of the total space occur in the exact sequence
\[
 0\longrightarrow\pi_{r+1}(E_\alpha)
 \longrightarrow A\xrightarrow{\alpha}B
 \longrightarrow\pi_r(E_\alpha)\longrightarrow0.
\]
This gives the two groups and proves $\pi$-finiteness. A section chooses a path to zero continuously over the base, that is, a nullhomotopy of $K(\alpha,r+1)$. By the calculation of components this is possible exactly for $\alpha=0$.
\end{proof}

For $B=A$ the identity homomorphism gives a contractible total space, hence the point object of Theorem~\ref{hx:sharp-family-bound}. The zero homomorphism gives the product $K(A,r+1)\times K(B,r)$. For $A=B=C_2$ and $r=1$ these are already two distinct bundles over a base with only constant finite-set families. Varying $B$ gives a second way of recovering~$A$. The pointed classes form the functor $B\mapsto\operatorname{Hom}(A,B)$ on finite abelian groups, which determines $A$ by Yoneda.

\subsection{A finite calculation in simplicial degrees}

How many simplices enter the calculation for $K(A,2)$? Take the simplicial abelian group $G_\bullet$ of normalized $2$-cocycles on the standard simplices with values in~$A$. A $q$-simplex consists of entries
\[
 (a_{ijk})_{0\leq i<j<k\leq q},\qquad
 a_{jk\ell}-a_{ik\ell}+a_{ij\ell}-a_{ijk}=0
 \quad(i<j<k<\ell).
\]
Faces restrict the entries and degeneracies repeat indices, with a repeated-index entry assigned zero. We may prescribe the entries $a_{0ij}$, $1\leq i<j\leq q$, freely. Indeed the equations involving vertex zero give
\[
 a_{ijk}=a_{0jk}-a_{0ik}+a_{0ij}\qquad(0<i<j<k).
\]
Substitution makes all the other equations identities. In particular,
\[
 |G_q|=|A|^{\binom q2}.
\]
For the normalized chain complex we intersect the kernels of $d_i$ for $i>0$. If $q\geq3$, each $a_{0ij}$ occurs on a face omitting some positive vertex other than $i,j$, and so vanishes in this intersection. In degree two there is a single unrestricted entry, and in lower degrees there are none. Thus the normalized complex has just $A$ in degree two, identifying the realization with $K(A,2)$. For $A=C_2$ we obtain
\begin{center}
\begin{tabular}{lrrrrr}
\toprule
Simplicial degree $q$ & 0 & 1 & 2 & 3 & 4\\
\midrule
Number of simplices $|G_q|$ & 1 & 1 & 2 & 8 & 64\\
\bottomrule
\end{tabular}
\end{center}

For $\mathcal L_1(K(C_2,2))$, Theorem~\ref{hr:thm-finite-descent} requires the categories of groupoid-valued families on the first four levels of the table. Maps between given families need only the first three. What becomes of the $64$ simplices in degree four? They belong to the presentation of the base, whose simplicial identities we have already ensured by using cocycles. The distinction between constructing a base and descending families on it becomes especially clear for a nontrivial associator.

\section{Finite two-types with the same homotopy groups}
\label{hx:section-k}

Do the fundamental group, the second homotopy group and the action of the former on the latter suffice to determine the category of groupoid-valued families? For a connected two-type the remaining datum is a class in degree three, the associativity class of the corresponding coherent $2$-group \cite[Section~8.3]{BaezLauda}. A single nonzero value of a cocycle will suffice to distinguish two such categories.

\begin{proposition}\label{hx:c2-k}
There are connected $\pi$-finite two-types $X_0,X_1$ with
\[
 \pi_1(X_i)\cong C_2,\qquad
 \pi_2(X_i)\cong C_2,
\]
and trivial fundamental-group action, such that $X_0$ and
$X_1$ are not equivalent. Their zero-truncated family categories
are both equivalent to $\mathbf{FinSet}^{C_2}$, whereas their
one-truncated family categories are not equivalent.
\end{proposition}

\begin{proof}
Write $C_2=\{0,1\}$ additively and take trivial coefficients $\mathbb F_2$. The normalized three-cochain
\[
 k(g,h,\ell)=gh\ell\in\mathbb F_2
\]
is a cocycle. In fact its differential is
\begin{align*}
 (\delta k)(g,h,\ell,t)
  ={}&k(h,\ell,t)+k(g+h,\ell,t)+k(g,h+\ell,t)\\
     &+k(g,h,\ell+t)+k(g,h,\ell).
\end{align*}
On expansion every monomial occurs twice. On the other hand, a normalized two-cochain $c$ can be nonzero only at $(1,1)$, and
\[
 (\delta c)(1,1,1)
   =c(1,1)+c(0,1)+c(1,0)+c(1,1)=0.
\]
This rules out $k=\delta c$ since $k(1,1,1)=1$.

Represent this nonzero class by a map $k:BC_2\to K(C_2,3)$ and compare the two spaces
\[
 X_1=\operatorname{hofib}(k),\qquad
 X_0=BC_2\times K(C_2,2).
\]
Both project to $BC_2$ with fibre $K(C_2,2)$. The homotopy exact sequence gives the stated groups and no further positive homotopy groups. The two bundles are principal, so monodromy acts by translations of the connected group $K(C_2,2)$ and the action on $\pi_2$ is trivial.

The projections to $BC_2$ are intrinsic up to equivalence, since they are the first Postnikov truncations. For $X_0$ this projection has a section. For $X_1$ a section would nullhomotope $k$. Thus an equivalence of the two total spaces would give a contradiction even if we allowed the identification of their first truncations to vary.

Finite-set families on either space are just finite $C_2$-sets by Lemma~\ref{lem:base-truncation}. An equivalence between the categories of groupoid-valued families would induce an equivalence on their full categories of models, because the defining preservation conditions are intrinsic. Corollary~\ref{cor:truncation-recognition} identifies these model categories with $X_0$ and $X_1$ themselves, which we have just distinguished.
\end{proof}

\subsection{A finite crossed module and its associator}

The cocycle above can arise even from a strictly associative tensor product. To see how, consider
\begin{equation}\label{hx:crossed-module}
 \partial:C_4\longrightarrow C_4,
 \qquad \partial(u)=2u,
 \qquad t\cdot u=(-1)^t u.
\end{equation}
These data form a crossed module. Equivariance follows from $2(-1)^t u=2u$ in the abelian target. For the Peiffer identity, $\partial u$ acts trivially since it is even, and conjugation by $u$ is trivial in the source. We have $\ker\partial=\{0,2\}\cong C_2$ with trivial induced action and $\coker\partial=C_2$.

Form the strict monoidal groupoid with objects $t\in C_4$ and arrows $u:t\to t+\partial u$. Composition adds labels. Tensor adds objects, and on arrows with sources $t,t'$ it gives the label $u+t\cdot u'$. The crossed-module identities ensure functoriality. All objects are tensor-invertible, so the nerve is the loop space of the delooping. The components of this loop space give $\coker\partial$, and the isotropy at the unit gives $\ker\partial$.

The associator appears when we replace each component by one object. Choose $s(0)=0,s(1)=1$ in the target $C_4$. The chosen representatives fail to be additive by the boundary of
\[
 a(g,h)=gh\in C_4,\qquad
 \partial a(g,h)=s(g)+s(h)-s(g+h).
\]
Thus $a(g,h)$ labels an arrow from $s(g+h)$ to $s(g)+s(h)$. We can expand $s(g+h+\ell)$ into three summands in two orders. Expanding the last pair in the second step introduces the action of $s(g)$ on $a(h,\ell)$. Subtracting the label for the other order gives the kernel element
\[
 \kappa(g,h,\ell)
  =s(g)\cdot a(h,\ell)+a(g,h+\ell)
       -a(g+h,\ell)-a(g,h).
\]
This vanishes if any argument is zero. The remaining value is
\[
 \kappa(1,1,1)=-1-1=2\in\ker\partial.
\]
Under $2\mapsto1$ from the kernel to $C_2$ this is exactly the cocycle of Proposition~\ref{hx:c2-k}. The crossed module $0:C_2\to C_2$ with trivial action instead gives $X_0$.

In the resulting skeletal description, the objects are $g\in C_2$, each has automorphism group $C_2$, and there are no arrows between distinct objects. Tensor on both objects and arrows is addition and the unit constraints are identities. Keeping all these data fixed, the two associators are $0$ and $k(g,h,\ell)$. The pentagon for the latter is precisely the equation $\delta k=0$.

\begin{remark}[The pentagon is an independent condition]
\label{hx:pentagon}
Repeat the skeletal construction with objects $C_3$ and trivial coefficients $C_2$. Take the proposed associator $b$ to be $1$ at $(1,1,1)$ and zero elsewhere. Each individual arrow is defined and the unit constraints are satisfied, yet
\[
 (\delta b)(1,1,1,2)=1.
\]
Indeed only the last term of the differential is nonzero. Thus one must still check a four-input equation to obtain a coherent $2$-group. The degree-three bound for descent at $n=1$ starts with a simplicial presentation satisfying its identities. It concerns the additional data needed to specify a family on that base.
\end{remark}

\subsection{Finite calculations}

The script \texttt{verify\_higher\_examples.py} enumerates the four-tuples in the cocycle and pentagon calculations, the two normalized $C_2$ two-cochains, and the instances of the crossed-module identities in \eqref{hx:crossed-module}. It also enumerates the cocycles on $\Delta^q$ for $K(C_2,2)$ through $q=4$ and evaluates the $C_2/\mathbb F_3$ differentials of~\eqref{hs:eq-differential} in the sharpness examples for levels $0$ through $8$.

\section{The universal parameter of an exact functor}
\label{sec:universal-parameter}

For evaluation at a point $x$, the object $P_x$ had two uses. A map out of it into $A$ was a point of $A_x$, and the identity of $P_x$ gave a distinguished point of its own fibre. We now ask for the corresponding object when we replace evaluation by an arbitrary exact functor $F:\C\to\D$. The analogue of a point of $A_x$ is a section of $F(A)$. Retaining the choice of this section will be essential.

Write $\Fun^{\mathrm{ex}}$ for the full category of functors preserving finite limits, finite coproducts and effective epimorphisms. Suppose $\C$ and $\D$ satisfy the recognition theorem at the same level~$n$, and write
\[
 \C\simeq\mathcal L_n(X),\qquad
 \D\simeq\mathcal L_n(Y)
\]
with $X,Y$ both $\pi$-finite $(n+1)$-types. For $A\in\C$ put
\[
 \pi_A^*:\C\longrightarrow\C/A,
 \qquad B\longmapsto(B\times A\longrightarrow A).
\]
Let $Z_A\to X$ be the family corresponding to~$A$. Its total space is a $\pi$-finite $(n+1)$-type, and we have
\begin{equation}\label{eq:slice-as-family-category}
 \C/A\simeq\mathcal L_n(Z_A).
\end{equation}
To see this, compose a family over~$Z_A$ with the projection to~$X$. If its fibres are $n$-truncated, the composite has $n$-truncated fibres since $Z_A\to X$ does. Conversely a map of such families over~$X$ has fibres over~$Z_A$ given by fibres of maps of $n$-types. Finiteness in both directions follows from Lemma~\ref{hx:finite-fibres}. Thus the same recognition theorem applies to the slice.

\begin{lemma}[Finite relative left adjoints]
\label{lem:finite-relative-left-adjoint}
Every exact functor $F:\C\to\D$ admits a left adjoint $F_!$.
This adjoint satisfies the projection formula
\begin{equation}\label{eq:finite-projection-formula}
 F_!(B\times F(A))\simeq F_!(B)\times A,
 \qquad A\in\C,\ B\in\D.
\end{equation}
Put $P_F=F_!(1_\D)$. Under Theorem~\ref{thm:finite-duality},
if $F=f^*$ for $f:Y\to X$, then $P_F$ is the relative
$n$-truncation of $Y\to X$, with fibres
\begin{equation}\label{eq:relative-parameter-fibres}
 (P_F)_x\simeq\tau_{\leq n}\operatorname{hofib}_x(f).
\end{equation}
\end{lemma}

\begin{proof}
Write $F\simeq f^*$ by Theorem~\ref{thm:finite-duality}. For unrestricted families the left adjoint simply composes $V\to Y$ with $f:Y\to X$. The resulting fibres can be too large in degree, so we follow composition by relative $n$-truncation. This is left adjoint to inclusion of the $n$-truncated families, and the composite has fibre
\[
 \tau_{\leq n}(V\times_X\{x\}).
\]
Before truncation this space fibres over $\operatorname{hofib}_x(f)$ with fibres those of $V\to Y$. Both base and fibres are $\pi$-finite, hence so is the total space by Lemma~\ref{hx:finite-fibres}. We therefore get the required adjunction on the finite subcategories.

For $B$ represented by $V\to Y$, the comparison in \eqref{eq:finite-projection-formula} reads on fibres
\[
 \tau_{\leq n}\bigl((V\times_X\{x\})\times A_x\bigr)
 \simeq\tau_{\leq n}(V\times_X\{x\})\times A_x.
\]
Indeed truncation preserves products and leaves $A_x$ unchanged. These identifications are natural in $x$ and hence give the formula for families. Taking $V=Y$ over $Y$ gives \eqref{eq:relative-parameter-fibres}.
\end{proof}

Write $u_F:1_\D\to F(P_F)$ for the unit at the terminal object, or equivalently the section corresponding to $\id_{P_F}$. To specify what it means to factor $F$ through the addition of a parameter of type~$A$, form
\[
 \mathcal R_A(F)=
 \operatorname{hofib}_{F}\left(
 \Fun^{\mathrm{ex}}(\C/A,\D)
 \xrightarrow{\,J\mapsto J\pi_A^*\,}
 \Fun^{\mathrm{ex}}(\C,\D)\right).
\]
A point consists of $J$ together with an equivalence $J\pi_A^*\simeq F$. Both functor categories are groupoids by finite higher Galois duality, so this fibre records all the identifications between such choices.

\begin{theorem}[Universal parameter and exact slice factorization]
\label{thm:universal-parameter}
Let $F:\C\to\D$ be exact.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The pair $(P_F,u_F)$ represents all parameters which
acquire a chosen section after applying $F$. More precisely, there are natural equivalences
\begin{equation}\label{eq:all-parameter-factorizations}
 \mathcal R_A(F)
 \simeq\Map_\D(1_\D,F(A))
 \simeq\Map_\C(P_F,A).
\end{equation}
For a section $a:1_\D\to F(A)$, the corresponding functor is
\begin{equation}\label{eq:section-factor-functor}
 J_a(B\longrightarrow A)=
 1_\D\mathbin{\times}_{F(A)}F(B).
\end{equation}
\item There is a canonical factorization
\begin{equation}\label{eq:canonical-parameter-factor}
 \C\xrightarrow{\ \pi_{P_F}^*\ }
 \C/P_F\xrightarrow{\ J_F\ }\D,
 \qquad F\simeq J_F\pi_{P_F}^*,
\end{equation}
where $J_F=J_{u_F}$ is fully faithful and exact.
More generally, $J_a$ is fully faithful if and only if the
map $P_F\to A$ corresponding to $a$ is an equivalence.
Consequently \eqref{eq:canonical-parameter-factor} is, up to
contractible choice, the unique slice factorization whose
second functor is fully faithful.
\item The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $F$ is fully faithful.
\item $P_F\simeq1_\C$.
\item $u_F$ is homotopic to $F(s)$ for a section
$s:1_\C\to P_F$.
\item For every $A\in\C$, every section of $F(A)$ is
homotopic to the image of a section of $A$.
\end{enumerate}
Under these conditions the comparison of section spaces is an
equivalence, including all higher homotopies.
\item $F$ is conservative if and only if
$P_F\to1_\C$ is an effective epimorphism.
\end{enumerate}
\end{theorem}

\begin{proof}
The slice has a distinguished section, the diagonal
\[
 1_{\C/A}\longrightarrow\pi_A^*A.
\]
Any factorization $J\pi_A^*\simeq F$ takes it to a section $a:1_\D\to F(A)$. This determines $J$ on every object. Indeed, pulling the diagonal back along $\pi_A^*(B\to A)$ gives the object $B\to A$ of the slice. Since $J$ preserves that square, its value is \eqref{eq:section-factor-functor}.

Conversely, apply $F$ to a map over $A$ and then pull back along~$a$. Both operations preserve finite limits, and finite coproducts and effective epimorphisms are stable under base change. Thus $J_a$ is exact. On $B\times A\to A$ the pullback identifies canonically with $F(B)$, and the diagonal recovers $a$ under this identification. These inverse constructions use functorial pullback squares, so they identify the spaces of choices, including the specified equivalence over $F$ and all higher homotopies. This proves the first equivalence in \eqref{eq:all-parameter-factorizations}. The second is adjunction.

To decide when $J_a$ is fully faithful, first observe that any exact functor $T$ between categories of this form satisfies, by Lemma~\ref{lem:finite-relative-left-adjoint},
\[
 T_!T(A)\simeq A\times T_!(1).
\]
Under this equivalence the counit is projection onto $A$. It is invertible for all $A$ precisely when it is invertible for $A=1$. The counit criterion for a fully faithful right adjoint thus reads
\begin{equation}\label{eq:fullfaithful-terminal-parameter}
 T\text{ is fully faithful}\quad\Longleftrightarrow\quad
 T_!(1)\simeq1.
\end{equation}

We can compute the test object for $J_a$ directly. For $D\in\D$ the left adjoint sends $D$ to $F_!D\to A$, the transpose of $D\to1_\D\xrightarrow{a}F(A)$. Indeed the space of maps from $D$ into $J_a(B\to A)$ is the fibre of $\Map_\D(D,F(B))\to\Map_\D(D,F(A))$ at this composite. Adjunction identifies it with the corresponding mapping space in $\C/A$. In particular,
\[
 (J_a)_!(1_\D)=(P_F\longrightarrow A)
 \quad\text{in }\C/A.
\]
This object is terminal in the slice exactly when its structure map is an equivalence. By \eqref{eq:fullfaithful-terminal-parameter} this proves the criterion for $J_a$. For $u_F$ the structure map is the identity, giving \eqref{eq:canonical-parameter-factor}. With $A$ fixed the fully faithful factorizations form $\operatorname{Eq}_{\C}(P_F,A)$. Allowing $A$ to vary by equivalences gives the space of paths in $\C^\simeq$ starting at $P_F$ with free endpoint. This space contracts to the constant path, proving the uniqueness in~(ii).

For~(iii), \eqref{eq:fullfaithful-terminal-parameter} gives (a)$\Leftrightarrow$(b). Under~(b), the comparison of section spaces is precomposition with the equivalence $P_F\to1_\C$ by~(i), so we obtain~(d) in all degrees. Applying~(d) to $u_F$ gives~(c). Finally, under adjunction the equality $u_F\simeq F(s)$ in~(c) becomes
\[
 \id_{P_F}\simeq
 \bigl(P_F\longrightarrow1_\C\xrightarrow{s}P_F\bigr).
\]
This makes $s$ an inverse to $P_F\to1_\C$, proving~(b).

For~(iv) use $F\simeq f^*$. If $f$ meets every component of $X$, equivalences of families can be tested on the image of $f$. If a component is missed, take the map $\varnothing\to *$ on that component and the identity of $*$ elsewhere. Pullback makes this map an equivalence. Thus conservativity is equivalent to nonemptiness of all the homotopy fibres of $f$. By \eqref{eq:relative-parameter-fibres} this says exactly that $P_F$ covers~$1$.
\end{proof}

The pairs $(A,a)$ form an undercategory $\C_{P_F/}$, with initial object $(P_F,u_F)$. One might ask whether a section of $P_F$ alone suffices in part~(iii). For the diagonal $F:\Fn\to\Fn\times\Fn$ we have $P_F=*\amalg *$. Either summand supplies a section, but $u_F$ selects different summands in the two factors. Thus neither section induces the required one.

In terms of spaces, \eqref{eq:canonical-parameter-factor} comes from
\begin{equation}\label{eq:connected-truncated-factor}
 Y\xrightarrow{q}Z\xrightarrow{p}X,
 \qquad Z=(\tau_{\leq n}^{X}Y)_{\mathrm{total}}.
\end{equation}
The fibres of $p$ are $n$-truncated. Those of $q$ are $n$-connected, meaning that their $n$-truncations are contractible. This is the connected--truncated factorization of spaces \cite[Sections~5.5.6 and~6.5.1]{LurieHTT}. The parameter construction recovers its middle term from the exact functor.

\subsection{Changing the parameter and descending along it}

\begin{proposition}[Composition and change of parameters]
\label{prop:universal-parameter-calculus}
For exact functors $F:\C\to\D$ and $G:\D\to\mathcal E$ between categories recognized at the same level~$n$,
there is a natural equivalence
\begin{equation}\label{eq:parameter-composition}
 P_{GF}\simeq F_!(P_G).
\end{equation}
For $A\in\C$, the induced exact functor
$F_A:\C/A\to\D/F(A)$ has universal parameter
\begin{equation}\label{eq:parameter-basechange}
 P_{F_A}\simeq(A\times P_F\longrightarrow A).
\end{equation}
Consequently full faithfulness can be checked after a finite
effective-epimorphic parameter extension. If $A\to1$ is an
effective epimorphism, then $F_A$ is fully faithful if and
only if $F$ is fully faithful.
\end{proposition}

\begin{proof}
Apply the left adjoint $F_!G_!$ of the composite to the terminal object to obtain \eqref{eq:parameter-composition}. For $F_A$, transposing $D\to F(A)$ gives the left adjoint $F_!D\to A$. In particular, the terminal object goes to the counit $F_!F(A)\to A$. By the projection formula this is $A\times P_F\to A$, as in \eqref{eq:parameter-basechange}. Theorem~\ref{thm:universal-parameter}(iii) now asks whether $P_F\to1$ becomes invertible over~$A$. If $A\to1$ is an effective epimorphism, its pullback detects equivalences, proving the last assertion.
\end{proof}

\begin{corollary}[Finite descent from the universal parameter]
\label{cor:universal-parameter-descent}
For an exact functor $F:\C\to\D$, the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $F$ is conservative.
\item $P_F\to1_\C$ is an effective epimorphism.
\item Restriction along the powers of $P_F$ induces an equivalence
\begin{equation}\label{eq:universal-parameter-descent}
 \C\simeq
 \lim_{[q]\in\Delta_{\leq n+2}}\C/P_F^{q+1}.
\end{equation}
\end{enumerate}
Mapping spaces between compatible objects in this limit
are determined through degree $n+1$. Both degree bounds
are optimal among conservative exact functors.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:universal-parameter}(iv) gives (i)$\Leftrightarrow$(ii). Assume~(ii). The total family $Z\to X$ of $P_F$ meets every component, so its \v{C}ech nerve realizes to $X$. Mapping this realization into $\mathcal F_n$ and using \eqref{eq:slice-as-family-category} in each degree gives
\[
 \C\simeq\lim_\Delta\C/P_F^{q+1}.
\]
Theorem~\ref{hr:thm-finite-descent} gives the bounds for objects and maps. If~(ii) fails, every power of $P_F$ misses the same component. The map $\varnothing\to *$ on that component, extended by the identity elsewhere, becomes an equivalence in every slice. Thus restriction cannot be an equivalence as in~(iii).

For optimality take evaluation $\mathcal L_n(BC_2)\to\mathcal F_n$. Its parameter is the regular $C_2$-torsor. The terms of the descent diagram are then $\mathcal F_n^{C_2^q}$, precisely the diagram of Proposition~\ref{hs:prop-sharp-actions} in which both bounds are attained.
\end{proof}

\subsection{Full faithfulness and the connectivity of fibres}

\begin{corollary}[Homotopy criterion for full faithfulness]
\label{cor:fullfaithful-homotopy}
Let $f:Y\to X$ be a map of $\pi$-finite $(n+1)$-types.
The exact functor $f^*:\mathcal L_n(X)\to\mathcal L_n(Y)$
is fully faithful if and only if every homotopy fibre of
$f$ is $n$-connected. Equivalently, $f$ is bijective on
components, induces isomorphisms on $\pi_i$ for
$1\leq i\leq n$, and induces surjections on $\pi_{n+1}$
at every base point.
\end{corollary}

\begin{proof}
By \eqref{eq:relative-parameter-fibres} and Theorem~\ref{thm:universal-parameter}(iii), each fibre must have contractible $n$-truncation, and this suffices. The homotopy exact sequence translates connectedness of all the fibres into bijectivity on components and surjectivity on fundamental groups. This gives the assertion for $n=0$. Vanishing of the next $n$ fibre groups gives exactly the additional injectivity and surjectivity conditions in higher degrees.
\end{proof}

\begin{example}[Finite group images]
Let $\varphi:H\to G$ be a homomorphism of finite groups and $n=0$. Take $F:\operatorname{Fin}G\text{-}\mathrm{Set}\to\operatorname{Fin}H\text{-}\mathrm{Set}$ to be restriction. A section of a restricted $G$-set is an $\im\varphi$-fixed point. Choosing such a point is the same as mapping out of the transitive $G$-set
\[
 P_F=G/\im\varphi.
\]
The canonical factorization is restriction to $\im\varphi$ followed by inflation along $H\twoheadrightarrow\im\varphi$. Indeed the slice over the orbit is identified with $\im\varphi$-sets by taking the fibre at its identity coset. Inflation is fully faithful. For a general parameter $A$ with a chosen $H$-fixed point the second functor is fully faithful exactly when the corresponding orbit map $G/\im\varphi\to A$ is an isomorphism.
\end{example}

\begin{example}[Higher image parameters]
For $n\geq1$ take a homomorphism $\alpha:B\to A$ of finite abelian groups and consider pullback along
\[
 f=K(\alpha,n+1):K(B,n+1)\longrightarrow K(A,n+1).
\]
The homotopy fibre has $\pi_{n+1}=\ker\alpha$ and $\pi_n=\coker\alpha$, with no other nonzero groups. Factoring $\alpha$ through its image gives first a map with $n$-connected fibres and then a map with $n$-truncated fibres. Thus the universal parameter is
\begin{equation}\label{eq:em-universal-parameter}
 K(\im\alpha,n+1)\longrightarrow K(A,n+1).
\end{equation}
Its fibre is $K(\coker\alpha,n)$, so $f^*$ is fully faithful precisely for surjective~$\alpha$.

For $B=0$ and $A\ne0$ every fibre of the parameter is connected. Passing to components would therefore make it terminal. Yet the family $*\to K(A,n+1)$ has no section, and its fibre $K(A,n)$ at the base point has points. This is exactly the obstruction supplied by the point object of Theorem~\ref{hx:sharp-family-bound}.
\end{example}

\begin{proposition}[The first failure in a Postnikov projection]
\label{prop:postnikov-detection-profile}
Let $r\geq1$ and let $p:E\to B$ be a Postnikov projection
from a connected $\pi$-finite $r$-type to its $(r-1)$-truncation.
Assume $\pi_r(E)$ is nonzero. Then pullback has the following
three regimes.
\begin{center}
\begin{tabular}{ll}
\toprule
Semantic level & Behaviour of $p^*$\\
\midrule
$0\leq n\leq r-2$ & equivalence\\
$n=r-1$ & fully faithful and not essentially surjective\\
$n\geq r$ & conservative and not fully faithful\\
\bottomrule
\end{tabular}
\end{center}
At the final range, the induced functor on homotopy categories
is not full. The first range is empty when $r=1$.
\end{proposition}

\begin{proof}
For $n\leq r-2$ the two bases have the same $(n+1)$-truncation, so Corollary~\ref{cor:truncation-recognition} gives an equivalence. At $n=r-1$ that corollary would require $p$ itself to be an equivalence, impossible since $\pi_r(E)\ne0$.

For $n\geq r-1$ the bases already lie within the range of Corollary~\ref{cor:fullfaithful-homotopy}. Each fibre is $K(\pi_r(E),r)$ with the appropriate transport over the base. It is $(r-1)$-connected but fails to be $r$-connected. Hence pullback is still fully faithful at $r-1$, and ceases to be so at $r$. Conservativity holds throughout since $p$ meets every component. In the last range fullness on homotopy categories would therefore imply full faithfulness by Proposition~\ref{prop:lex-full-faithfulness}, a contradiction.
\end{proof}

The transition from level $r-2$ to level $r-1$, when $r\geq2$, is particularly instructive. At the lower level the top Postnikov class of $E$ is invisible. At the higher level we must take it into account even to decide whether a given exact functor extends. We turn to this extension problem.

\section{Relative Postnikov obstructions for exact functors}
\label{sec:relative-postnikov}

In Proposition~\ref{prop:postnikov-detection-profile} the first change in the category of families occurs when the top homotopy group of the base becomes visible. Suppose that we already have an exact functor at the preceding level. Can we extend it to the new one? Finite duality turns this into the problem of constructing a map between two Postnikov extensions. Even after we specify what the map should do on the new homotopy groups, we have to compare the two ways of forming an extension with the same base and the same coefficients.

M\o ller and Scherer~\cite[Lemma~2.1]{MollerSchererPostnikov} describe the Eilenberg--Mac Lane fibrations we need. For the homotopy groups of their section spaces we use M\o ller~\cite[Theorem~3.1]{MollerSections}. For the existence question one can compare cohomology classes. To recover the natural automorphisms of a lift we will need the space in which these classes are components.

\subsection{Local coefficients and affine maps}

For a space~$B$, let~$A:B\to\mathbf{Ab}_{\mathrm{fin}}$ be a local system of finite abelian groups. Transport in~$A$ factors through the fundamental groupoid of~$B$ and acts by isomorphisms. Applying~$K(-,q)$ fibrewise, for~$q\geq0$, gives a family~$K_B(A,q)\to B$ with a zero section. Its space of sections is
\begin{equation*}
 \mathcal H^q(B;A)=\Gamma_BK_B(A,q)
       =\Map_{\mathcal S/B}(B,K_B(A,q))\,.
\end{equation*}
Addition makes this an abelian group object in spaces, with group of components~$H^q(B;A)$. Taking loops at the zero section commutes with the limit defining sections. Since~$\Omega_B K_B(A,q)=K_B(A,q-1)$ for~$q\geq1$, iteration gives
\begin{equation}\label{eq:postnikov-section-homotopy}
 \pi_i\mathcal H^q(B;A)=H^{q-i}(B;A)
       \quad(0\leq i\leq q),
 \qquad \pi_i\mathcal H^q(B;A)=0\quad(i>q)\,.
\end{equation}
Translation carries the calculation in positive degrees to any other base section.

A fibration whose fibres are of type~$K(A_b,r)$ need have no preferred section. A \emph{band identification} specifies an isomorphism of its local system of~$r$th homotopy groups with~$A$. We retain this identification unless explicitly stated otherwise. To see what remains to be specified once the band is fixed, consider first a single fibre.

\begin{lemma}[Affine maps and banded extensions]
\label{lem:postnikov-affine}
For abelian groups~$D,C$ and~$r\geq1$, the map
\begin{equation}\label{eq:affine-em-maps}
 K(C,r)\times\operatorname{Hom}(D,C)
       \longrightarrow\Map(K(D,r),K(C,r)),\qquad
 (c,\alpha)\longmapsto c+K(\alpha,r)\,,
\end{equation}
is an equivalence. In these coordinates composition is given by
\begin{equation*}
 (c,\alpha)\circ(d,\beta)=(c+\alpha(d),\alpha\beta)\,.
\end{equation*}
For a local system~$A$ on~$B$, the space of fibrations over~$B$ with Eilenberg--Mac Lane fibres in degree~$r$ and band identification~$A$ is equivalent to
\begin{equation}\label{eq:banded-extension-space}
 \mathcal H^{r+1}(B;A)\,.
\end{equation}
It is also the space of torsors under~$K_B(A,r)$ in~$\mathcal S/B$.
\end{lemma}

\begin{proof}
A map out of~$K(D,r)$ determines a point of~$K(C,r)$ by evaluation at zero. Subtract that point. The remaining map is pointed, and its homotopy class lies in
\begin{equation*}
 \widetilde H^r(K(D,r);C)=\operatorname{Hom}(D,C)\,,
\end{equation*}
where the equality follows from the Hurewicz theorem and the universal coefficient sequence. The higher homotopy groups of the pointed mapping space are reduced cohomology groups in degrees below~$r$ and hence vanish. Thus the pointed map is determined up to contractible choice by its homomorphism on~$\pi_r$. Restoring the value at zero gives~\eqref{eq:affine-em-maps}. In functorial simplicial abelian models the formula for composition follows by substitution.

In particular the group of self-equivalences of~$K(A,r)$ is the semidirect product~$K(A,r)\rtimes\operatorname{Aut}(A)$. Delooping gives the split fibration of M\o ller and Scherer~\cite[Lemma~2.1]{MollerSchererPostnikov}
\begin{equation*}
 K(A,r+1)\longrightarrow B\operatorname{Aut}(K(A,r))
       \longrightarrow B\operatorname{Aut}(A)\,.
\end{equation*}
On a connected component of~$B$, choose a fibre group and use it for~$A$ in this display. The map to~$B\operatorname{Aut}(A)$ records the band. Fixing the band with its identification leaves the space of lifts of this map to the middle term. The semidirect product description identifies the pullback of the displayed fibration with the associated family~$K_B(A,r+1)$. Its sections give~\eqref{eq:banded-extension-space}, separately on each component if the fibre groups vary. Finally, this family deloops~$K_B(A,r)$ in the slice over~$B$, so the same sections classify torsors. The universal torsor is the fibrewise path fibration starting at zero.
\end{proof}

Thus a particular classifying section~$\kappa$ gives a model of the extension. Over~$b$ take the paths from zero to~$\kappa(b)$. A path between two classifying sections now gives an equivalence of the corresponding extensions by concatenation. This is the extra information we would lose by passing immediately to~$[\kappa]\in H^{r+1}(B;A)$.

\subsection{The space of lifts}

Fix~$r\geq2$ and two~$\pi$-finite~$r$-types~$X,Y$. Their preceding stages are
\begin{equation*}
 B_X=\tau_{\leq r-1}X,\qquad B_Y=\tau_{\leq r-1}Y\,.
\end{equation*}
The top homotopy groups give local systems~$A_X,A_Y$ on these bases. Choose classifying sections for the Postnikov projections,
\begin{equation*}
 \kappa_X\in\mathcal H^{r+1}(B_X;A_X),\qquad
 \kappa_Y\in\mathcal H^{r+1}(B_Y;A_Y)\,.
\end{equation*}
We seek a map~$Y\to X$ inducing a prescribed map~$f:B_Y\to B_X$ and a prescribed homomorphism
\begin{equation*}
 \alpha:A_Y\longrightarrow f^*A_X
\end{equation*}
of local systems. The homomorphism~$\alpha$ may have a nonzero kernel or a proper image. We can nevertheless extend the structure group of the torsor~$Y$ along~$K(\alpha,r)$. The resulting torsor and~$f^*X$ are now over the same space~$B_Y$ with the same band~$f^*A_X$. Their classifying sections are~$\alpha_*\kappa_Y$ and~$f^*\kappa_X$.

There is one choice to make precise before comparing these sections. A homotopy from the induced lower map to~$f$ is part of the lifting data. Indeed, as~$f$ varies, homotopy transports the coefficient system~$f^*A_X$. Let~$\mathsf D_r(Y,X)$ be the space of pairs~$(f,\alpha)$, fibred over~$\Map(B_Y,B_X)$ with discrete fibre
\begin{equation*}
 \operatorname{Hom}_{\mathrm{LocAb}(B_Y)}
       (A_Y,f^*A_X)
\end{equation*}
at~$f$ and with this transport. Truncation and the induced map on top homotopy groups give
\begin{equation}\label{eq:postnikov-data-map}
 \Map(Y,X)\longrightarrow\mathsf D_r(Y,X)\,.
\end{equation}
We call its homotopy fibre over~$(f,\alpha)$ the space~$\mathsf{Lift}_r(f,\alpha)$ of \emph{marked lifts}. In particular, the top homomorphism is compared with~$\alpha$ using the chosen lower homotopy.

The marking has a direct meaning for exact functors. The lower category sits inside the given one as its~$(r-2)$-truncated objects,
\begin{equation*}
 \bigl(\mathcal L_{r-1}(X)\bigr)_{\leq r-2}
       =\mathcal L_{r-2}(X)
       \simeq\mathcal L_{r-2}(B_X)\,.
\end{equation*}
For the equality, the point families of~$X$ belong to~$\mathcal L_{r-1}(X)$ and mapping out of them is evaluation. They therefore detect pointwise truncation. Conversely, a family of truncated objects is truncated in the functor category, as one sees by forming diagonals pointwise. The equivalence follows from Lemma~\ref{lem:base-truncation}.

Exact functors preserve this subcategory by the diagonal criterion. Under Theorem~\ref{thm:finite-duality} their restriction is induced by~$\Map(Y,X)\to\Map(B_Y,B_X)$, since pulling back a family from the lower stage commutes with truncating the base map. Thus~$\mathsf{Lift}_r(f,\alpha)$ classifies exact functors
\begin{equation*}
 \mathcal L_{r-1}(X)\longrightarrow\mathcal L_{r-1}(Y)
\end{equation*}
with a chosen identification of their restriction with~$f^*:\mathcal L_{r-2}(B_X)\to\mathcal L_{r-2}(B_Y)$ and with induced band map~$\alpha$.

\begin{theorem}[Relative Postnikov lifting for exact functors]
\label{thm:relative-postnikov-lifts}
For the data above there is a natural equivalence
\begin{equation}\label{eq:postnikov-lift-path-space}
 \mathsf{Lift}_r(f,\alpha)\simeq
 \operatorname{Path}_{\mathcal H^{r+1}(B_Y;f^*A_X)}
       (\alpha_*\kappa_Y,f^*\kappa_X)\,.
\end{equation}
In particular the following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A lift exists if and only if
\begin{equation}\label{eq:relative-postnikov-obstruction}
 o_r(f,\alpha)
   =f^*[\kappa_X]-\alpha_*[\kappa_Y]
   =0\quad\text{in }H^{r+1}(B_Y;f^*A_X)\,.
\end{equation}
\item When nonempty, the lift space is a torsor under
\begin{equation}\label{eq:postnikov-lift-torsor}
 \mathcal H^r(B_Y;f^*A_X)\,.
\end{equation}
Its components form a torsor under~$H^r(B_Y;f^*A_X)$. For any lift~$L$,
\begin{equation}\label{eq:postnikov-lift-homotopy}
 \pi_i(\mathsf{Lift}_r(f,\alpha),L)
   \cong H^{r-i}(B_Y;f^*A_X)\quad(1\leq i\leq r)\,,
\end{equation}
and the groups in higher degrees vanish.
\item Relative to the prescribed lower functor and band map, the natural automorphisms of~$L$ form the space~$\Omega_L\mathsf{Lift}_r(f,\alpha)$. Its group of components is~$H^{r-1}(B_Y;f^*A_X)$ and its~$j$th homotopy group is~$H^{r-1-j}(B_Y;f^*A_X)$ for~$1\leq j\leq r-1$.
\end{enumerate}
These spaces are~$\pi$-finite. The description is natural in the Postnikov data and independent of the choice of an atlas for the semantic categories.
\end{theorem}

\begin{proof}
First fix the lower map. The universal property of truncation gives~$\Map(B_Y,B_X)\simeq\Map(Y,B_X)$. Hence the fibre of~$\Map(Y,X)\to\Map(B_Y,B_X)$ at~$f$ is~$\Map_{\mathcal S/B_Y}(Y,f^*X)$. We must select the maps in this fibre inducing~$\alpha$.

The decisive point is that prescribing~$\alpha$ already supplies equivariance for~$K(\alpha,r)$, up to contractible choice. To check this, consider the forgetful map from equivariant maps to maps inducing~$\alpha$. Locally we can choose origins in both torsors and trivialize their bands. The source fibre is then the free~$K(A_Y,r)$-space on one point, and the latter group acts on the target through~$K(\alpha,r)$. Evaluation at the generator identifies the equivariant mapping space with the target fibre. In these coordinates the forgetful map is~$c\mapsto c+K(\alpha,r)$, an equivalence onto the required component by~\eqref{eq:affine-em-maps}. Changing origins respects this description by the affine composition law. We have proved a fibrewise equivalence, so taking sections gives the corresponding equivalence over~$B_Y$.

Extend the structure group along~$\alpha$. The equivariant maps now correspond to maps from~$\alpha_*Y$ to~$f^*X$ as torsors under~$K_{B_Y}(f^*A_X,r)$. A map of torsors under the same group is an equivalence, as can be checked after choosing local origins. Lemma~\ref{lem:postnikov-affine} therefore identifies their mapping space with the paths in~\eqref{eq:postnikov-lift-path-space}. In particular, the direction of the path runs from the pushed-forward source to the pulled-back target.

The endpoints lie in the same component precisely under condition~\eqref{eq:relative-postnikov-obstruction}. If they do, the difference of two paths is a loop in an abelian group object, and
\begin{equation*}
 \Omega\mathcal H^{r+1}(B_Y;f^*A_X)
       =\mathcal H^r(B_Y;f^*A_X)\,.
\end{equation*}
This gives the torsor in~\eqref{eq:postnikov-lift-torsor}. Formula~\eqref{eq:postnikov-section-homotopy} computes its homotopy groups. Looping once more at~$L$ gives the relative automorphisms, since the identifications to be respected are included in the homotopy fibre defining the lift.

For finiteness, represent~$B_Y$ by a simplicial set finite in each degree, as in Theorem~\ref{hc:thm-simplicial}. One may construct such models from the bar constructions of finite groups and twisted path pullbacks of degreewise finite Eilenberg--Mac Lane models along the Postnikov tower. The normalized cochain groups with finite local coefficients are finite in each degree. This bounds the number of components and gives finiteness in~\eqref{eq:postnikov-lift-homotopy}. Finally, the model space of the category recovers~$X$, and restriction to its~$(r-2)$-truncated objects recovers the projection to~$B_X$. This projection determines the top local system and the extension that it classifies. The same holds for~$Y$. Pullback, change of coefficients and comparison of torsors all respect these identifications, proving the naturality assertion.
\end{proof}

For instance, at~$r=2$ the obstruction lies in~$H^3$. If it vanishes,~$H^2$ acts simply transitively on the marked equivalence classes. The two remaining groups~$H^1$ and~$H^0$ describe the components of the relative natural automorphisms and the automorphisms of such a transformation, respectively. How much of this choice can affect full faithfulness?

\begin{corollary}[Fully faithful and invertible lifts]
\label{cor:postnikov-faithful-lifts}
Suppose~$o_r(f,\alpha)=0$. A lift is fully faithful if and only if~$f$ is an equivalence and~$\alpha$ is surjective on every fibre. It is an equivalence if and only if both~$f$ and~$\alpha$ are equivalences. Thus in either case, if one lift has the required property, the whole torsor of Theorem~\ref{thm:relative-postnikov-lifts} has it, with the same relative automorphism spaces.
\end{corollary}

\begin{proof}
For a map~$Y\to X$ representing a lift, Corollary~\ref{cor:fullfaithful-homotopy} tests full faithfulness by asking that the~$(r-1)$-truncation of each homotopy fibre be contractible. The homotopy exact sequence says precisely that the map on the preceding stages is an equivalence and the top homomorphism is surjective. To make the map of~$r$-types an equivalence we need in addition injectivity in degree~$r$. Finite duality transfers this last condition to equivalence of functors.
\end{proof}

\subsection{Cochains and changes of marking}

To describe the choices explicitly we can replace the classifying sections by cocycles. Solving one linear equation gives the objects of the lift space. Keeping the lower cochains gives its morphisms and higher homotopies as well.

\begin{corollary}[Finite cochain description]
\label{cor:postnikov-cochains}
Choose a degreewise finite simplicial model of~$B_Y$ and normalized cocycles for the two classifying sections on this base. With~$A=f^*A_X$, write their difference as~$\delta=f^*\kappa_X-\alpha_*\kappa_Y\in Z^{r+1}(B_Y;A)$. Under Theorem~\ref{thm:relative-postnikov-lifts}, the marked lift space is the space of solutions to
\begin{equation}\label{eq:postnikov-cochain-solution}
 db=\delta,\qquad b\in C^r(B_Y;A)\,,
\end{equation}
including all cochain homotopies. For any solution~$b_0$, subtracting~$b_0$ identifies the solution space with the Dold--Kan space of the nonnegative chain complex
\begin{equation}\label{eq:postnikov-cochain-complex}
 D_i=
 \begin{cases}
 Z^r(B_Y;A),&i=0,\\
 C^{r-i}(B_Y;A),&1\leq i\leq r,\\
 0,&i>r,
 \end{cases}
 \qquad \partial=d\,.
\end{equation}
All groups in the complex are finite. The homotopy cardinality of a nonempty lift space is
\begin{equation}\label{eq:postnikov-lift-cardinality}
 |\mathsf{Lift}_r(f,\alpha)|
   =\prod_{q=0}^{r}|H^q(B_Y;A)|^{(-1)^{r-q}}\,.
\end{equation}
\end{corollary}

\begin{proof}
Work on one connected component of~$B_Y$ at a time. Let~$\widetilde B$ denote its universal cover and~$\pi$ its deck group. Writing~$A$ also for the fibre module, a section of~$K_{B_Y}(A,q)$ on this component is a~$\pi$-equivariant map~$\widetilde B\to K(A,q)$. The deck action makes the normalized chains of~$\widetilde B$ free over~$\mathbb Z[\pi]$. By the equivariant Eilenberg--Zilber comparison and Dold--Kan, the simplicial abelian group of these maps corresponds to the connective truncation of
\begin{equation*}
 \operatorname{Hom}_{\mathbb Z[\pi]}
       (C_*(\widetilde B),A[q])\,.
\end{equation*}
Here~$A[q]$ is concentrated in homological degree~$q$. Reversing cochain degrees about~$q$ and choosing the signs so that the differential is~$d$ gives the cochains in degrees~$q,q-1,\ldots,0$, with~$Z^q$ in chain degree zero.

For~$q=r+1$, a path has boundary the final cocycle minus the initial one, giving~\eqref{eq:postnikov-cochain-solution}. More explicitly, for a cocycle~$z$ on a cylinder and the positive interval chain~$[I]$, put~$T(c)=z(c\times[I])$ on~$r$-chains, with the local coefficients transported along the interval. The boundary formula for a product gives~$dT=(-1)^r(z_1-z_0)$, so in the convention~$db=\delta$ the primitive is~$b=(-1)^r T$. This accounts for the sign when the interval is placed on the right.

Subtracting~$b_0$ makes the endpoints agree. The resulting loop space is modeled by~\eqref{eq:postnikov-cochain-complex}, with homology~$H^{r-i}(B_Y;A)$ in degree~$i$. Taking the alternating product of the group orders, counting components in degree zero, gives~\eqref{eq:postnikov-lift-cardinality}.
\end{proof}

So far the homotopy identifying a lower map with~$f$ has been fixed. Changing this homotopy can turn two distinct marked lifts into equivalent functors. To measure the effect we allow the two endpoints of the path in~\eqref{eq:postnikov-lift-path-space} to move.

\begin{proposition}[Transport of marked lifts]
\label{prop:postnikov-gauge}
Let~$d=(f,\alpha)$ and write~$\mathsf D_r(Y,X)_d$ for its connected component. The space of exact functors with data in this component is the homotopy quotient
\begin{equation}\label{eq:postnikov-gauge-quotient}
 \mathsf{Lift}_r(f,\alpha)\mathbin{\!//\!}
       \Omega_d\mathsf D_r(Y,X)\,,
\end{equation}
with action given by transport in~\eqref{eq:postnikov-data-map}. Its components are the orbits of~$\pi_1(\mathsf D_r(Y,X),d)$ on~$\pi_0\mathsf{Lift}_r(f,\alpha)$.

Suppose the lift space is nonempty and a loop~$\gamma$ at~$d$ has trivial coefficient transport. Let~$e_\gamma:B_Y\times S^1\to B_X$ be evaluation along the loop and~$\alpha_\gamma$ the resulting band map over the product. Identify~$e_\gamma^*A_X$ with the pullback of~$A=f^*A_X$ by an identification restricting to the identity over~$B_Y\times\{*\}$. Then transport on marked components is translation by
\begin{equation}\label{eq:postnikov-gauge-slant}
 \left(e_\gamma^*[\kappa_X]
       -(\alpha_\gamma)_*\operatorname{pr}_{B_Y}^*[\kappa_Y]
       \right)/[S^1]
       \in H^r(B_Y;A)\,.
\end{equation}
Here paths run from~$\alpha_*\kappa_Y$ to~$f^*\kappa_X$ as in~\eqref{eq:postnikov-lift-path-space}. We identify loops of sections with cohomology by right slant, taking the coefficient of the positive generator of~$H^1(S^1;\mathbb Z)$ written on the right.
\end{proposition}

\begin{proof}
The component~$\mathsf D_r(Y,X)_d$ is the classifying space of its based loop space. Consequently the total space of~\eqref{eq:postnikov-data-map} over this component is the homotopy quotient of the fibre at~$d$ by transport. Taking components gives the orbit assertion.

Under the stipulated coefficient identification both endpoints move in a single section space. Write~$\eta_0$ and~$\eta_1$ for their loops. A path~$\lambda$ between the endpoints returns, up to homotopy, as the concatenation of the reverse of~$\eta_0$, then~$\lambda$, then~$\eta_1$. Its displacement is therefore the class of~$\eta_1$ minus that of~$\eta_0$. Under~\eqref{eq:postnikov-section-homotopy} with the stated loop convention these classes are the right slants of the pulled-back target and the pushed-forward source, giving~\eqref{eq:postnikov-gauge-slant}. In the presence of nontrivial coefficient transport the difference of two lifts is itself transported. The action is then affine, with this transport as its linear part.
\end{proof}

One can also forget the identification of the band of an extension. In that problem one fixes the base~$B$ and the isomorphism class of a local system~$A$. The group acting on the space of extensions is now the group of changes of the identification with~$A$. By Lemma~\ref{lem:postnikov-affine} the moduli space is
\begin{equation}\label{eq:postnikov-band-quotient}
 \mathcal H^{r+1}(B;A)\mathbin{\!//\!}
       \operatorname{Aut}_{\mathrm{LocAb}(B)}(A)\,.
\end{equation}
This quotient retains the stabilizers as well as the orbits on cohomology. In~\eqref{eq:postnikov-gauge-quotient} the bands of the two extensions remain identified throughout.

\subsection{The first stage and the tower of lifts}

To start the induction one has to allow a nonabelian fundamental group. Write the two finite groupoids as
\begin{equation*}
 X_1=\coprod_{i\in I}BH_i,\qquad
 Y_1=\coprod_{j\in J}BG_j
\end{equation*}
for finite sets~$I,J$ and finite groups~$H_i,G_j$. A functor~$Y_1\to X_1$ chooses a component~$\sigma(j)$ for each~$j$, then a homomorphism~$G_j\to H_{\sigma(j)}$. A natural transformation acts on the homomorphism by conjugation in~$H_{\sigma(j)}$. Thus the automorphism group of~$\varphi:G\to H$ is~$C_H(\varphi(G))$. Finite duality gives
\begin{equation}\label{eq:first-stage-nonabelian}
 \Fun^{\mathrm{lex},\amalg,\mathrm{epi}}
       (\mathcal L_0(X_1),\mathcal L_0(Y_1))
 \simeq
 \coprod_{\sigma:J\to I}\prod_{j\in J}
 \bigl(\operatorname{Hom}(G_j,H_{\sigma(j)})
              \mathbin{\!//\!}H_{\sigma(j)}\bigr)\,.
\end{equation}
In the subsequent stages the new group is abelian. The initial centralizers still matter, since they supply loops in the space of lower maps that can identify lifts.

\begin{corollary}[The finite tower of exact-functor lifts]
\label{cor:finite-postnikov-tower}
Let~$X,Y$ be~$\pi$-finite~$R$-types for~$R\geq1$, and put~$X_r=\tau_{\leq r}X$,~$Y_r=\tau_{\leq r}Y$. The space of exact functors~$\Fun^{\mathrm{lex},\amalg,\mathrm{epi}}(\mathcal L_{R-1}(X),\mathcal L_{R-1}(Y))$ is obtained from~\eqref{eq:first-stage-nonabelian} by~$R-1$ applications of Theorem~\ref{thm:relative-postnikov-lifts}, retaining the data spaces and their loop actions. At stage~$r$ the obstruction for a lower map~$f_{r-1}:Y_{r-1}\to X_{r-1}$ and band map~$\alpha_r$ is
\begin{equation*}
 f_{r-1}^*[\kappa_{X,r}]
      -(\alpha_r)_*[\kappa_{Y,r}]
 \in H^{r+1}(Y_{r-1};f_{r-1}^*\pi_rX)\,,
\end{equation*}
and each nonempty homotopy fibre is a torsor under~$\mathcal H^r(Y_{r-1};f_{r-1}^*\pi_rX)$.
\end{corollary}

\begin{proof}
Given~$\Map(Y_{r-1},X_{r-1})$, form the space of possible top homomorphisms over it. Over each connected component of this data space, recover the total space of~\eqref{eq:postnikov-data-map} by Proposition~\ref{prop:postnikov-gauge} from the indicated homotopy fibre and its transport. The result is~$\Map(Y_r,X_r)$. Iterating for~$2\leq r\leq R$ gives~$\Map(Y,X)$, and finite duality identifies the required functor space at each step.
\end{proof}

In particular the input to the next obstruction is a map~$f_r$ obtained by solving the preceding problem. Merely listing the cohomology groups at each stage would lose both the dependence on this map and the identifications among its possible choices.

\subsection{A parity obstruction with twisted coefficients}

Even a fixed lower identity and a surjective band map can fail to lift. To make the effect depend on the degree, take~$B=BC_2$, let~$A=\mathbb Z/4_{-}$ carry the sign action, and give~$C=\mathbb F_2$ the trivial action. Reduction modulo two is the unique surjection of local systems
\begin{equation*}
 q:A\longrightarrow C\,.
\end{equation*}
Its effect on cohomology is particularly sensitive to the sign action.

A normalized~$d$-cochain on~$C_2$ is determined by its value on the tuple of~$d$ nonidentity elements. Every interior face of the next tuple multiplies two such elements to the identity and contributes zero. With coefficients in~$A$ the outer faces contribute~$-1+(-1)^{d+1}$, giving the complex
\begin{equation}\label{eq:twisted-cyclic-cochains}
 \mathbb Z/4\xrightarrow{\,2\,}\mathbb Z/4
       \xrightarrow{\,0\,}\mathbb Z/4
       \xrightarrow{\,2\,}\mathbb Z/4
       \xrightarrow{\,0\,}\cdots \,.
\end{equation}
Thus, for~$j\geq0$,
\begin{equation*}
 H^0(B;A)=\{0,2\},\qquad
 H^{2j+1}(B;A)=A/2A\cong C_2,\qquad
 H^{2j+2}(B;A)=\{0,2\}\cong C_2\,.
\end{equation*}
All the differentials for~$C$ vanish. In odd degree a generator for~$A$ is represented by~$1$, and in even degree by~$2$. Reduction therefore induces an isomorphism in positive odd degrees and zero in positive even degrees.

\begin{proposition}[Parity of fully faithful lifts]
\label{prop:twisted-postnikov-parity}
For~$r\geq2$, let~$Y_r\to B$ have band~$A$ in degree~$r$ and the nonzero Postnikov class~$[\kappa_Y]\in H^{r+1}(B;A)$. Put~$X_r=B\times K(C,r)$, with band~$C$ and zero class. Over the identity of their common lower category~$\mathcal L_{r-2}(B)$, an exact lift
\begin{equation}\label{eq:twisted-postnikov-functor}
 \mathcal L_{r-1}(X_r)\longrightarrow
       \mathcal L_{r-1}(Y_r)
\end{equation}
inducing~$q$ on the top groups exists precisely for odd~$r$. All such lifts are fully faithful. Their marked equivalence classes form a two-element torsor, and at each lift
\begin{equation*}
 \pi_i\mathsf{Lift}_r(\mathrm{id}_B,q)=C_2
       \quad(1\leq i\leq r)\,.
\end{equation*}
For even~$r$ the lower identity has no fully faithful lift for any choice of band map.
\end{proposition}

\begin{proof}
The target class is zero, so the obstruction reduces to~$-q_*[\kappa_Y]\in H^{r+1}(B;C)$. By~\eqref{eq:twisted-cyclic-cochains} it vanishes exactly when the cohomological degree~$r+1$ is even. In this case the lower identity and surjectivity of~$q$ give full faithfulness by Corollary~\ref{cor:postnikov-faithful-lifts}. The component and homotopy group formulas follow from~$H^d(BC_2;\mathbb F_2)=\mathbb F_2$ for all~$d\geq0$. For even~$r$ the same corollary forces any fully faithful lift to induce a surjection, hence to induce~$q$, whose obstruction is nonzero.
\end{proof}

Both spaces are~$\pi$-finite, with fundamental group~$C_2$ and top groups~$\mathbb Z/4$ and~$C_2$ with the indicated monodromy. What varies with~$r$ is the image of the source class in the cohomology of the target band. In the next calculation we keep both bands constant and allow the lower map to vary.

\section{Cyclic Postnikov families}
\label{sec:cyclic-lifting}

Suppose the fundamental group and the top homotopy group are both cyclic of the same odd prime order~$p$, and the action is trivial. Then a nonempty space of marked lifts in the family below always has~$p$ components. On forgetting the marking all~$p$ may coalesce. Even when they remain distinct, the change of marking can affect the fundamental group of each component. We will compute both effects from the pullback of a single cohomology class.

\subsection{The scalar obstruction}

Put~$k=\mathbb F_p$ and identify~$C_p$ with its additive group. Write~$v$ for the identity homomorphism~$C_p\to k$ in degree one. With~$\beta$ the connecting map for~$0\to k\to\mathbb Z/p^2\to k\to0$, the cohomology ring is
\begin{equation*}
 H^*(BC_p;k)=k[u]\otimes\Lambda(v),\qquad |v|=1,\quad |u|=2,
 \qquad u=\beta v\,.
\end{equation*}
Indeed, for a generator~$g$ of~$C_p$ the periodic resolution alternates~$g-1$ and~$1+g+\cdots+g^{p-1}$~\cite[Example~3.2]{BrownLectures}. Both act by zero on~$k$, so cohomology has dimension one in each degree. The identity shift by two places represents a class whose Yoneda product implements periodicity. Since a homomorphism~$C_p\to\mathbb Z/p^2$ has image in~$p\mathbb Z/p^2$, it cannot lift~$v$. Hence~$\beta v$ is nonzero and is itself a periodicity generator. Graded commutativity gives~$v^2=0$ since~$p$ is odd. See also~\cite[Examples~3.41 and~3E.1--3E.2]{HatcherAT}.

Use the generators
\begin{equation*}
 \xi_{2j}=u^j,\qquad \xi_{2j+1}=vu^j\,.
\end{equation*}
For~$r\geq2$ and~$c\in k$ choose the extension of~$BC_p$ with constant band~$k$ in degree~$r$ and invariant~$c\xi_{r+1}$, represented by
\begin{equation*}
 X_c^{(r)}=\operatorname{hofib}
       \bigl(c\xi_{r+1}:BC_p\longrightarrow K(k,r+1)\bigr)\,.
\end{equation*}
The notation includes the projection to~$BC_p$ and the band identification. In particular, the coefficient~$c$ is measured in a fixed copy of~$k$.

A proposed map from~$X_{c_Y}^{(r)}$ to~$X_{c_X}^{(r)}$ prescribes two scalars~$a,b\in k$. On the base take~$f_a:BC_p\to BC_p$ induced by~$g\mapsto ag$, and on the band take multiplication~$\alpha_b$ by~$b$. Write~$\mathcal L_{a,b}(c_Y,c_X)$ for the space of such maps together with an identification of the lower map with~$f_a$. By Theorem~\ref{thm:finite-duality} this is also the space of marked exact functors in the reverse direction,
\begin{equation*}
 \mathcal L_{r-1}(X_{c_X}^{(r)})
       \longrightarrow\mathcal L_{r-1}(X_{c_Y}^{(r)})\,.
\end{equation*}

\begin{theorem}[Marked cyclic lifts]
\label{thm:cyclic-lift-moduli}
Put~$e_r=\lceil(r+1)/2\rceil$. The space~$\mathcal L_{a,b}(c_Y,c_X)$ is nonempty precisely when
\begin{equation}\label{eq:cyclic-lift-equation}
             a^{e_r}c_X=b c_Y\quad\text{in }k\,.
\end{equation}
In this case its components form a~$k$-torsor and at every point
\begin{equation*}
 \pi_i\mathcal L_{a,b}(c_Y,c_X)\cong k\quad(1\leq i\leq r),
 \qquad \pi_i=0\quad(i>r)\,.
\end{equation*}
There is a noncanonical equivalence
\begin{equation}\label{eq:cyclic-lift-space}
       \mathcal L_{a,b}(c_Y,c_X)
             \simeq\prod_{i=0}^{r}K(k,i)\,.
\end{equation}
If~$c_X=c_Y=1$, each~$a\ne0$ admits exactly one band map, given by~$b=a^{e_r}$, and every lift of this pair is an equivalence.
\end{theorem}

\begin{proof}
Pullback by~$f_a$ multiplies~$v$ by~$a$ and, by naturality of the Bockstein, multiplies~$u$ by~$a$ as well. Thus each factor of the monomial~$\xi_{r+1}$ contributes one power of~$a$. There are~$e_r$ factors, so the obstruction in Theorem~\ref{thm:relative-postnikov-lifts} is~$(a^{e_r}c_X-bc_Y)\xi_{r+1}$. If~$c_X=c_Y=1$ and~$a\ne0$, equation~\eqref{eq:cyclic-lift-equation} forces~$b=a^{e_r}\ne0$. The map then induces isomorphisms on both nonzero homotopy groups.

Once the obstruction vanishes, choose a lift as origin. The resulting pointed space is equivalent to~$\Map(BC_p,K(k,r))$, with homotopy groups~$H^{r-i}(BC_p;k)=k$ for~$0\leq i\leq r$. To obtain~\eqref{eq:cyclic-lift-space} from these groups, use the cochain complex of Corollary~\ref{cor:postnikov-cochains}. Over a field one can split the cycles off from the chains and the boundaries off from the cycles. The complex is then the direct sum of its homology with zero differential and a contractible complex. Applying Dold--Kan gives the stated product.
\end{proof}

\subsection{Forgetting the lower marking}

A marked lift records a homotopy to~$f_a$. To forget it, allow the lower map to move in the component of~$f_a$, keeping the two band identifications fixed. Write~$\mathcal U_{a,b}(c_Y,c_X)$ for the space of maps inducing~$(a,b)$ with this convention. All conjugations of~$f_a$ in~$C_p$ are trivial and its centralizer is~$C_p$, so~\eqref{eq:first-stage-nonabelian} gives the base of the fibre sequence
\begin{equation}\label{eq:cyclic-unmarked-fibration}
 \mathcal L_{a,b}(c_Y,c_X)\longrightarrow
 \mathcal U_{a,b}(c_Y,c_X)\longrightarrow
 \Map(BC_p,BC_p)_{f_a}\simeq BC_p\,.
\end{equation}
The band map remains constant along the base. Thus~$\mathcal U$ is the homotopy quotient of~$\mathcal L$ by the loop group~$C_p$. The first question is how this group permutes the marked components.

\begin{proposition}[Translation of the marked components]
\label{prop:cyclic-gauge}
Assume~\eqref{eq:cyclic-lift-equation}. With the right-slant convention of Proposition~\ref{prop:postnikov-gauge}, a loop~$t\in C_p=k$ acts on the torsor of marked components by translation through
\begin{equation*}
 \begin{cases}
 c_X a^{r/2}t\,u^{r/2},&r\text{ even},\\[2pt]
 0,&r\text{ odd}.
 \end{cases}
\end{equation*}
If~$r$ is even and~$c_Xa\ne0$, the space~$\mathcal U$ is connected. If~$r$ is odd or~$c_Xa=0$, it has~$p$ components. Reversing the transport convention negates the translation and preserves these orbits.
\end{proposition}

\begin{proof}
Evaluation along the loop~$t$ gives~$F_t:BC_p\times S^1\to BC_p$ inducing~$(g,m)\mapsto ag+tm$ on fundamental groups. For the positive generator~$z\in H^1(S^1;k)$ this means
\begin{equation*}
 F_t^*v=av+tz,\qquad F_t^*u=au\,.
\end{equation*}
The second equality uses~$\beta z=0$. The source endpoint in Theorem~\ref{thm:relative-postnikov-lifts} is constant, so we need only the coefficient of~$z$ in the target endpoint~$F_t^*(c_X\xi_{r+1})$. For~$r=2j$ the factor~$v$ in~$vu^j$ contributes~$tz$, giving the coefficient~$c_Xa^jt u^j$. For~$r=2j-1$ the monomial~$u^j$ contains no such factor.

A nonzero translation homomorphism~$k\to k$ is surjective and acts transitively. A zero homomorphism leaves each component fixed. These are precisely the two possibilities for the components of the total space in~\eqref{eq:cyclic-unmarked-fibration}.
\end{proof}

For a self-equivalence the scalar~$a$ must be a unit. The orbit calculation counts the classes over each unit. To determine the group under composition we must also know how a lift of a unit conjugates the classes over~$1$.

\begin{corollary}[Components of the self-equivalence group]
\label{cor:cyclic-automorphism-group}
For~$p$ odd,~$k=\mathbb F_p$ and~$X=X_1^{(r)}$ with~$r\geq2$, the group of unmarked homotopy classes of self-equivalences is
\begin{equation}\label{eq:cyclic-automorphism-group}
 \pi_0\Aut(X)\cong
 \begin{cases}
 k^\times,&r\text{ even},\\
 k\times k^\times,&r\text{ odd}.
 \end{cases}
\end{equation}
In odd degree the additive factor consists of vertical translations with classes in~$H^r(BC_p;k)$. The group of components of the exact self-equivalences of~$\mathcal L_{r-1}(X)$ has the same description.
\end{corollary}

\begin{proof}
A self-equivalence acts by units~$a,b$ on~$\pi_1$ and~$\pi_r$. Theorem~\ref{thm:cyclic-lift-moduli} forces~$b=a^{e_r}$ and realizes every~$a$. Thus the action on~$\pi_1$ gives a surjection
\begin{equation*}
 \rho:\pi_0\Aut(X)\longrightarrow k^\times\,.
\end{equation*}
Before forgetting the lower homotopy, the classes over~$a=1$ are~$H^r(BC_p;k)$ with the identity as origin. Indeed, they are translations of the~$K(k,r)$-torsor by sections, so composition adds their classes. The kernel of~$\rho$ is obtained by forgetting the marking on these translations. In even degree Proposition~\ref{prop:cyclic-gauge} leaves only one class, proving the first case of~\eqref{eq:cyclic-automorphism-group}.

For~$r=2j-1$ all translations survive, giving~$\ker\rho\cong k$. Let~$T$ be a lift of~$a$. Conjugating a translation of class~$\gamma$ by~$T$ changes the class to
\begin{equation*}
            b\,(f_a^{-1})^*\gamma\,.
\end{equation*}
Indeed,~$T^{-1}$ changes the point in the base by~$f_a^{-1}$, and the affine formula for~$T$ multiplies differences within a fibre by~$b$. Now~$f_a^*$ acts on the generator~$vu^{j-1}$ by~$a^j$. Since~$b=a^j$, the two factors cancel. We have a central extension
\begin{equation*}
 0\longrightarrow k\longrightarrow\pi_0\Aut(X)
       \xrightarrow{\rho}k^\times\longrightarrow1\,.
\end{equation*}
To split it, lift a generator of~$k^\times$ to~$t$. Its~$(p-1)$st power lies in the additive kernel. Multiplication by~$p-1$ on that kernel is invertible, so there is a unique correction to~$t$ by a central element making this power the identity. The corrected lift generates a complement of order~$p-1$, giving the second case of~\eqref{eq:cyclic-automorphism-group}.

Passing to pullbacks reverses composition by finite higher Galois duality. Both groups just computed are abelian and hence agree with their opposite groups.
\end{proof}

\subsection{Evaluation on the whole mapping component}

For odd~$r$ every loop in the lower mapping component fixes each marked class. The calculation used only the restriction of the universal evaluation map to a circle. The degree-two generator of the parameter space necessarily restricts to zero on a circle. On the whole parameter space~$BC_p$ the same generator can already change the fundamental group of a component of lifts.

\begin{proposition}[Higher homotopy of unmarked cyclic lifts]
\label{prop:cyclic-higher-gauge}
Keep the source and target band identifications fixed and assume~\eqref{eq:cyclic-lift-equation}. Put~$B=BC_p$ and~$d=r+1$. Then
\begin{equation}\label{eq:cyclic-gauge-homotopy-fibre}
 \mathcal U_{a,b}(c_Y,c_X)
 \simeq\operatorname{hofib}_0\left(
 \Psi_{a,b}:BC_p\longrightarrow\Map(B,K(k,d))_0\right)\,.
\end{equation}
The target is the component of the zero cohomology class. For~$\mu_a:B\times BC_p\to B$ induced by~$(g,t)\mapsto ag+t$, the class adjoint to~$\Psi_{a,b}$ is
\begin{equation}\label{eq:cyclic-universal-gauge-class}
 c_X\mu_a^*\xi_d-bc_Y\operatorname{pr}_1^*\xi_d
       \in H^d(B\times BC_p;k)\,.
\end{equation}
In particular the following formulas hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For even~$r$ and~$c_Xa\ne0$, there is a noncanonical equivalence
\begin{equation}\label{eq:cyclic-even-unmarked-space}
       \mathcal U_{a,b}(c_Y,c_X)
       \simeq\prod_{i=1}^{r}K(k,i)\,.
\end{equation}
\item For~$r=2j-1$ with~$j\geq2$, put~$m=c_Xj a^{j-1}\in k$. At every point~$L$,
\begin{equation}\label{eq:cyclic-odd-unmarked-fundamental-group}
 \pi_1(\mathcal U_{a,b}(c_Y,c_X),L)\cong
 \begin{cases}
 C_{p^2},&m\ne0,\\
 C_p\times C_p,&m=0.
 \end{cases}
\end{equation}
The~$i$th homotopy group is~$k$ for~$2\leq i\leq r$ and vanishes for~$i>r$.
\end{enumerate}
For~$X=X_1^{(r)}$ this gives
\begin{equation}\label{eq:cyclic-aut-fundamental-group}
 \pi_1(\Aut(X),\id_X)\cong
 \begin{cases}
 C_p,&r\text{ even},\\
 C_{p^2},&r\text{ odd and }p\nmid(r+1)/2,\\
 C_p\times C_p,&r\text{ odd and }p\mid(r+1)/2.
 \end{cases}
\end{equation}
The same formula gives the group of homotopy classes of natural automorphisms of the identity exact functor of~$\mathcal L_{r-1}(X)$.
\end{proposition}

\begin{proof}
Let~$f$ vary over~$\Map(B,B)_{f_a}\simeq BC_p$. A lift over~$f$ is a path from~$bc_Y\xi_d$ to~$f^*(c_X\xi_d)$ in~$\Map(B,K(k,d))$. Subtract the constant initial endpoint. We obtain paths from zero to the value of a map~$\Psi_{a,b}$, giving~\eqref{eq:cyclic-gauge-homotopy-fibre}. The evaluation functor sends a source arrow~$g$ to~$ag$ and a natural automorphism~$t$ to~$t$. Hence its map on classifying spaces is~$\mu_a$, giving~\eqref{eq:cyclic-universal-gauge-class}. Restriction to the first factor gives zero in~$H^d(B;k)$ by~\eqref{eq:cyclic-lift-equation}, so the image lies in the indicated component.

We need a splitting in which the coordinates of this map can be read from its cohomology class. As in the proof of~\eqref{eq:cyclic-lift-space}, split the truncated cochain complex over~$k$. Omitting the component group gives
\begin{equation*}
 \Map(B,K(k,d))_0\simeq\prod_{i=1}^{d}K(k,i)\,.
\end{equation*}
For the~$i$th projection use the identification~$H^{d-i}(B;k)\cong k$ taking~$\xi_{d-i}$ to~$1$, including~$\xi_0=1$. Concretely, evaluate on a cycle dual to~$\xi_{d-i}$. Under chain adjunction the resulting coordinate of~$\Psi_{a,b}$ pairs with a parameter cycle of degree~$i$ by evaluating~\eqref{eq:cyclic-universal-gauge-class} on the exterior product of the two cycles, source first. Thus these projections extract the K\"unneth components. Making the splitting in simplicial~$k$-modules is important here. A general splitting as spaces could mix the coordinates by nonlinear cohomology operations.

Use subscripts~$s$ and~$g$ for the source and the parameter copies of~$BC_p$, respectively. Naturality gives
\begin{equation*}
 \mu_a^*v=a v_s+v_g,\qquad
 \mu_a^*u=a u_s+u_g\,.
\end{equation*}
The second equality is where evaluation on the whole component differs from evaluation on a circle.

\emph{Odd degree.} For~$r=2j-1$ the term free of~$u_g$ cancels against the source endpoint. The remaining class is
\begin{equation}\label{eq:cyclic-odd-gauge-polynomial}
 c_X\sum_{\ell=1}^{j}\binom{j}{\ell}
       a^{j-\ell}u_s^{j-\ell}u_g^\ell\,.
\end{equation}
All the odd coordinates vanish. The coordinate in~$K(k,2\ell)$ is represented by
\begin{equation}\label{eq:cyclic-odd-gauge-coordinate}
 c_X\binom{j}{\ell}a^{j-\ell}u_g^\ell
       \in H^{2\ell}(BC_p;k)\,.
\end{equation}
In particular the first coordinate vanishes and the second is~$m u_g$. A choice of a component of the fibre fixes the path in the first,~$K(k,1)$, factor up to contractible choice. For the fundamental group we may also omit the factors in degrees at least three, since their loop spaces are simply connected. The resulting fibre over~$BC_p$ is that of the class~$m u_g$ with values in~$K(k,2)$. Hence each component gives the central extension
\begin{equation*}
 0\longrightarrow k\longrightarrow\pi_1(\mathcal U,L)
       \longrightarrow C_p\longrightarrow1\,.
\end{equation*}
Here the coefficients are constant. In particular the action of the fundamental group of the target on higher groups is trivial, and the extension class is independent of the chosen lift to the universal cover of the target. The normalization of the second projection above fixes its coefficient.

Represent~$u_g$ by the carry cocycle, obtained by lifting residues to integers in~$\{0,\ldots,p-1\}$ in the Bockstein calculation. With the corresponding identification of the kernel the group law on pairs~$(x,s)\in\{0,\ldots,p-1\}\times k$ is
\begin{equation*}
 (x,s)(y,t)=
 \left(x+y\bmod p,
 s+t+m\left\lfloor\frac{x+y}{p}\right\rfloor\right)\,.
\end{equation*}
For~$m=0$ the extension splits. Otherwise~$(1,0)^p=(0,m)$, so~$(1,0)$ has order~$p^2$. This proves~\eqref{eq:cyclic-odd-unmarked-fundamental-group}. For~$i\geq2$ the domain in~\eqref{eq:cyclic-gauge-homotopy-fibre} is a~$1$-type, so the exact sequence gives~$\pi_i\mathcal U=\pi_{i+1}\Map(B,K(k,d))_0$. This is~$H^{r-i}(B;k)=k$ through~$i=r$ and zero thereafter.

\emph{Even degree.} For~$r=2j$ the factor~$v$ contributes both a source term and a parameter term. After cancellation of the constant coordinate, expanding~$(a v_s+v_g)(a u_s+u_g)^j$ gives
\begin{align*}
 \Psi_{2\ell}&:
 c_X\binom{j}{\ell}a^{j-\ell+1}u_g^\ell,
       &&1\leq\ell\leq j,\\
 \Psi_{2\ell+1}&:
 c_X\binom{j}{\ell}a^{j-\ell}v_g u_g^\ell,
       &&0\leq\ell\leq j\,.
\end{align*}
The first coordinate is multiplication by~$c_Xa^j$ from~$BC_p$ to~$K(k,1)$. In case~\textup{(i)} this is an equivalence. Taking its homotopy fibre first leaves a contractible space mapping to~$W=\prod_{i=2}^{r+1}K(k,i)$. Since~$W$ is connected, the remaining fibre is equivalent, after a choice of path, to~$\Omega W$. This proves~\eqref{eq:cyclic-even-unmarked-space}.

For the identity component take~$a=b=c_X=c_Y=1$. In odd degree the coefficient~$m$ becomes~$j$, giving exactly the divisibility test in~\eqref{eq:cyclic-aut-fundamental-group}. Finite duality carries the identity map to the identity functor and identifies the based loop spaces, as required.
\end{proof}

\subsection{The first surviving Postnikov class}

If~$p\mid j$, the second coordinate in~\eqref{eq:cyclic-odd-gauge-coordinate} vanishes. This explains the split fundamental group, but it leaves open which higher coordinates survive. To find the first one it suffices to ask for the lowest positive power of~$u_g$ in~\eqref{eq:cyclic-odd-gauge-polynomial}. Once this power is known, the rest of the polynomial will contribute only loop factors.

\begin{corollary}[The homotopy type of a cyclic automorphism component]
\label{cor:cyclic-padic-component}
Let~$p$ be odd,~$k=\mathbb F_p$ and~$r=2j-1\geq3$. Write~$j=p^s q$ with~$p\nmid q$, set~$h=2p^s-1$, and define
\begin{equation*}
 E_s=
 \begin{cases}
 BC_{p^2},&s=0,\\
 X_1^{(h)},&s\geq1.
 \end{cases}
\end{equation*}
For~$X=X_1^{(r)}$ the identity component has a noncanonical decomposition
\begin{equation}\label{eq:cyclic-padic-component}
 \Aut(X)_{\id_X}\simeq
 E_s\times
 \prod_{\substack{1\leq i\leq r\\i\ne h}}K(k,i)\,.
\end{equation}
More generally, for every~$a\in k^\times$ and the compatible band map~$b=a^j$, there is an equivalence
\begin{equation*}
 \mathcal U_{a,a^j}(1,1)\simeq
 k\times E_s\times
 \prod_{\substack{1\leq i\leq r\\i\ne h}}K(k,i)\,,
\end{equation*}
where~$k$ is discrete. These are decompositions of spaces, with no compatibility required of the choices with composition.
\end{corollary}

\begin{proof}
In characteristic~$p$ we can raise to the~$p^s$th power before expanding the~$q$th power. This gives
\begin{equation*}
 (a u_s+u_g)^j-a^j u_s^j
 =\sum_{\ell=1}^{q}\binom q\ell
       a^{j-p^s\ell}u_s^{j-p^s\ell}u_g^{p^s\ell}\,.
\end{equation*}
The first nonzero coordinate thus occurs in~$K(k,2p^s)$ and is
\begin{equation*}
 \lambda u_g^{p^s},\qquad
 \lambda=q a^{j-p^s}\ne0\,.
\end{equation*}
Every later nonzero coordinate is a scalar multiple of a power of~$u_g^{p^s}$. The zero coordinate in degree one contributes the discrete loop factor~$k$.

Take the fibre of the first nonzero coordinate, writing~$E=\operatorname{hofib}(\lambda u^{p^s}:BC_p\to K(k,2p^s))$. To obtain the remaining factors of the full fibre, we must take the homotopy fibre of the induced map
\begin{equation*}
 E\longrightarrow
 W=\prod_{\substack{2\leq t\leq r+1\\t\ne2p^s}}K(k,t)\,.
\end{equation*}
On~$E$ the class~$\lambda u^{p^s}$ has a specified nullhomotopy. Since~$\lambda$ is a unit,~$u^{p^s}$ vanishes there and so does every one of its powers. Each coordinate of the map to~$W$ is therefore null. Choosing nullhomotopies in the finite product identifies the fibre with~$E\times\Omega W$.

For~$s=0$ the extension calculation in Proposition~\ref{prop:cyclic-higher-gauge} gives~$E\simeq BC_{p^2}$. For~$s\geq1$ rescale the coefficient group by~$\lambda^{-1}$ to identify~$E$ with~$X_1^{(h)}$. The omitted index~$2p^s$ in~$W$ becomes the omitted index~$h$ in~$\Omega W$. Restoring the discrete factor gives the full space of unmarked lifts. For~$a=1$, taking the component of the identity gives~\eqref{eq:cyclic-padic-component}.
\end{proof}

\begin{example}[The original extension in degree $2p-1$]
\label{ex:cyclic-gauge-frobenius}
Take~$r=2p-1$ and~$X=X_1^{(r)}$. Then~$j=p$, so every~$a\in k^\times$ has compatible band map~$b=a^p=a$. All intermediate binomial coefficients in~\eqref{eq:cyclic-odd-gauge-polynomial} vanish. The only remaining coordinate is the top one,~$u_g^p\in H^{2p}(BC_p;k)$, whose homotopy fibre is precisely~$X$. Consequently
\begin{equation*}
 \mathcal U_{a,a}(1,1)
 \simeq k\times X\times
               \prod_{i=1}^{2p-2}K(k,i)\,,
\end{equation*}
with discrete first factor, and
\begin{equation*}
 \Aut(X)_{\id_X}\simeq
 X\times\prod_{i=1}^{2p-2}K(k,i)\,.
\end{equation*}
Thus the fundamental group is the split group~$C_p\times C_p$, while the full space contains a factor with the original nonzero Postnikov class~$u^p$. Finite duality gives the same description for the identity component of the exact self-equivalences of~$\mathcal L_{2p-2}(X)$.
\end{example}

\subsection{Finite cochain representatives}

The carry in the extension law also supplies representatives for every obstruction used here. For residues written as integers from~$0$ to~$p-1$, put
\begin{equation*}
 v(g)=g\bmod p,\qquad
 u(g,h)=\left\lfloor\frac{g+h}{p}\right\rfloor\bmod p\,.
\end{equation*}
Adding three integers produces the same total carry in either order of association, so~$du=0$. The integer lift of~$v$ modulo~$p^2$ has coboundary~$p u$, which verifies the normalization~$u=\beta v$. Taking cup products gives~$\xi_j$ in every degree. For example, in degree~$r=2$ the invariant is represented by
\begin{equation*}
       \kappa_c(g,h,\ell)
          =cg\left\lfloor\frac{h+\ell}{p}\right\rfloor\bmod p\,.
\end{equation*}
For~$(p,r)=(3,2),(3,3),(3,4),(5,2)$ the supplementary script \texttt{verify\_relative\_examples.py} computes the ranks of the normalized bar differentials and tests~\eqref{eq:cyclic-lift-equation} for every quadruple~$(a,b,c_Y,c_X)$. It also checks the carry law and the first nonzero binomial coefficients over the ranges specified in \texttt{relative\_examples\_results.json}. The distinction between the orbit calculation of Proposition~\ref{prop:cyclic-gauge} and the full homotopy fibre is already visible in Example~\ref{ex:cyclic-gauge-frobenius}. In that example restricting the parameter to a loop annihilates the very class whose fibre recovers~$X$.

\section{Continuous semantics and uniform finite parameters}
\label{pf:section}

On a finite homotopy type one can choose a point in each component. Pullback to these points trivializes every family at once. Suppose instead that the base is given by a cofiltered system of finite approximations. A prescribed family can still be trivialized at a stage where it is defined. A second family may require a finer stage. We ask when a single finite atlas works for the whole category and, separately, when a single object represents the parameters of one exact functor.

Fix~$n\geq0$ and a cofiltered system
\begin{equation*}
 P=\{P_i\}_{i\in I}\in
 \operatorname{Pro}(\Sps_{\pi,\leq n+1})
\end{equation*}
of~$\pi$-finite~$(n+1)$-types. Its category of continuous finite~$n$-type families is the filtered colimit
\begin{equation}\label{pf:eq-continuous-families}
 \mathcal C_n(P)=\colim_{i\in I^{\op}}\mathcal L_n(P_i)\,.
\end{equation}
Here the transition functors are pullbacks and the colimit is taken in~$\operatorname{Cat}_\infty$. Thus each object has a representative at a finite stage. Maps and homotopies are represented after passing to common refinements. This construction depends only on the pro-object by the universal property of completion under cofiltered limits, applied contravariantly. The limit
\begin{equation*}
 \operatorname{mat}(P)=\lim_{i\in I}P_i
\end{equation*}
in spaces is called the materialization of~$P$. It will recover the space of models, while the pro-object retains the continuity of the families. Exact functors still preserve finite limits, finite coproducts and effective epimorphisms.

\subsection{Recovering the continuous category from a site}

Higher Stone duality gives a fully faithful functor on profinite spaces,
\begin{equation*}
 P\longmapsto\mathcal X_P
       =\lim_i\Fun(P_i,\Sps)\,,
\end{equation*}
where the limit is taken in the~$\infty$-category of~$\infty$-topoi and geometric morphisms. Materialization on profinite spaces is conservative~\cite[Theorems~4.4.3 and~4.4.8]{BGHExodromy}. To use these facts for exact functors we must recover the topos from the families in the prescribed range. The key observation is that a point over an~$(n+1)$-type already has~$n$-truncated fibres.

\begin{lemma}[A coherent site in the fixed range]
\label{pf:lem-site}
The~$\infty$-topos~$\mathcal X_P$ is bounded coherent and~$(n+1)$-localic. For the topology generated by finite jointly effective epimorphic families there are natural equivalences
\begin{equation}\label{pf:eq-site}
 \mathcal C_n(P)\simeq(\mathcal X_P)^{\coh}_{\leq n},
 \qquad
 \operatorname{Sh}_{\mathrm{eff}}(\mathcal C_n(P))
       \simeq\mathcal X_P\,.
\end{equation}
\end{lemma}

\begin{proof}
At each stage~$\Fun(P_i,\Sps)\simeq\Sps/P_i$ is bounded coherent. Pullback along a transition preserves truncated coherent families, since their total spaces are~$\pi$-finite and finite limits preserve~$\pi$-finiteness. Continuity of truncated coherent objects under these limits gives bounded coherence and the equivalence~\cite[Propositions~3.9.1--3.9.2]{BGHExodromy}
\begin{equation*}
 (\mathcal X_P)^{\coh}_{<\infty}
   \simeq\colim_i\Fun(P_i,\Sps_\pi)\,.
\end{equation*}
The test for~$n$-truncatedness uses finitely many diagonals followed by a test for equivalence. Finite limits commute with the filtered colimit, and any equivalence in it is witnessed after refinement. Thus every object on the left that is~$n$-truncated has an~$n$-truncated representative at some stage. The converse follows from left exactness of pullback. This proves the first equivalence of~\eqref{pf:eq-site}.

To prove the second, first take the larger site of all truncated coherent objects. Let~$A$ be such an object, represented by a family~$A_i\to P_i$. Its total space is~$\pi$-finite, so a point in each of its components gives a finite effective cover. Regarded as families over~$P_i$, these points have path spaces in~$P_i$ as fibres. They therefore belong to~$\mathcal L_n(P_i)$, even if~$A_i$ has fibres of higher degree. Pullback gives a finite cover of~$A$ by members of~$\mathcal C_n(P)$.

This makes~$\mathcal C_n(P)$ a basis closed under finite limits. For the comparison of sheaves we check the localic bound on both sites. The smaller site is locally~$n$-truncated, so its sheaf topos is~$(n+1)$-localic. The larger site presents~$\mathcal X_P$ by~\cite[Theorem~3.8.9]{BGHExodromy}. Each~$\Sps/P_i$ is~$(n+1)$-localic and the inclusion of such topoi preserves limits~\cite[Paragraph~3.2.3 and Example~3.2.8]{BGHExodromy}. Thus~$\mathcal X_P$ satisfies the same bound, and basis comparison~\cite[Corollary~3.12.14]{BGHExodromy} gives the second equivalence of~\eqref{pf:eq-site}.
\end{proof}

\begin{theorem}[Continuous duality in a fixed range]
\label{pf:thm-duality}
For~$P,Q\in\operatorname{Pro}(\Sps_{\pi,\leq n+1})$, pullback induces an equivalence
\begin{equation}\label{pf:eq-duality}
 \Map_{\operatorname{Pro}(\Sps_{\pi,\leq n+1})}(P,Q)
 \simeq
 \Fun^{\mathrm{lex},\amalg,\mathrm{epi}}
       \bigl(\mathcal C_n(Q),\mathcal C_n(P)\bigr)\,.
\end{equation}
The functor category includes all natural transformations, each of which is invertible. In particular
\begin{equation}\label{pf:eq-models}
 \Mod_n(\mathcal C_n(P))\simeq\operatorname{mat}(P)\,.
\end{equation}
For a pro-morphism~$f:P\to Q$, the map~$f$ is an equivalence if and only if~$f^*$ is an equivalence, and also if and only if the induced map of model spaces is an equivalence.
\end{theorem}

\begin{proof}
An exact functor~$H:\mathcal C_n(Q)\to\mathcal C_n(P)$ gives a functor from the site for~$\mathcal X_Q$ into~$\mathcal X_P$. Extend it by colimits from representables to presheaves. The site has finite limits and~$H$ preserves them, so this extension is left exact~\cite[Proposition~6.1.5.2]{LurieHTT}.

To descend the extension to sheaves, consider a finite covering family. Its image is again a cover since~$H$ preserves finite coproducts and effective epimorphisms. The intersections in its \v Cech nerve are finite pullbacks of site objects, and the extension therefore carries the augmented nerve to an effective cover with its \v Cech nerve. In particular it inverts the map from the realization to the covered representable. These maps generate the sheaf localization. By Lemma~\ref{pf:lem-site} we obtain an inverse-image functor
\begin{equation*}
 \widetilde H:\mathcal X_Q\longrightarrow\mathcal X_P\,.
\end{equation*}
This construction also extends natural transformations. Indeed, restriction along Yoneda is fully faithful on colimit-preserving extensions, and precomposition with the sheaf localization is fully faithful on the factored functors.

In the other direction any geometric morphism~$\mathcal X_P\to\mathcal X_Q$ is coherent because the target is Stone~\cite[Corollary~4.4.15]{BGHExodromy}. Its inverse image restricts to an exact functor between the coherent~$n$-truncated objects. The uniqueness just proved makes restriction and extension inverse. Stone duality now identifies the space of geometric morphisms with~$\Map(P,Q)$, and all transformations between their inverse images are invertible~\cite[Proposition~4.4.6]{BGHExodromy}. This proves~\eqref{pf:eq-duality} including its assertion about transformations.

Take the source prospace to be a point. Its family category is~$\Fn$, so
\begin{equation*}
 \Mod_n(\mathcal C_n(P))
   \simeq\Map_{\operatorname{Pro}(\Sps_\pi)}(*,P)
   \simeq\lim_iP_i\,,
\end{equation*}
as claimed in~\eqref{pf:eq-models}. Under this identification precomposition with~$f^*$ is~$\operatorname{mat}(f)$. If~$f^*$ is an equivalence then this induced map is an equivalence, and conservativity of materialization implies that~$f$ itself is an equivalence. The converse follows by pullback.
\end{proof}

\subsection{Descent of a prescribed lifting problem}

An object of~$\mathcal C_n(P)$ is defined at some finite stage by construction. It is less immediate that an exact functor into this category can be represented at one stage, even when the source is~$\mathcal L_n(X)$ for a~$\pi$-finite~$(n+1)$-type~$X$. There may be infinitely many objects in the source. Theorem~\ref{pf:thm-duality} replaces all their images by a single map to~$X$.

\begin{corollary}[Finite-stage descent for exact functors and lifts]
\label{pf:cor-certificates}
For a~$\pi$-finite~$(n+1)$-type~$X$ and a prospace~$P=\{P_i\}_i$ as above, the comparison
\begin{equation}\label{pf:eq-compact-functors}
 \colim_i
 \Fun^{\mathrm{lex},\amalg,\mathrm{epi}}
       (\mathcal L_n(X),\mathcal L_n(P_i))
 \longrightarrow
 \Fun^{\mathrm{lex},\amalg,\mathrm{epi}}
       (\mathcal L_n(X),\mathcal C_n(P))
\end{equation}
is an equivalence of spaces.

Let~$u:X\to B$ be a map of~$\pi$-finite~$(n+1)$-types. Suppose the exact functor~$F:\mathcal L_n(B)\to\mathcal C_n(P)$ is represented by~$F_i$ at stage~$P_i$. Denote by~$\operatorname{Lift}_F(u^*)$ the space of pairs~$(H,\eta)$ with~$H$ exact and
\begin{equation*}
 H:\mathcal L_n(X)\to\mathcal C_n(P),
 \qquad \eta:H\circ u^*\simeq F\,.
\end{equation*}
For a refinement~$j\to i$ write~$F_j$ for the pullback of~$F_i$. Then
\begin{equation}\label{pf:eq-compact-lifts}
 \operatorname{Lift}_F(u^*)
   \simeq
 \colim_{(j\to i)\in(I_{/i})^{\op}}
       \operatorname{Lift}_{F_j}(u^*)\,.
\end{equation}
In particular a lift exists precisely when it exists after a finite-stage refinement. Any specified equivalence or higher homotopy between lifts also descends after refinement.
\end{corollary}

\begin{proof}
Theorem~\ref{pf:thm-duality} identifies the target of~\eqref{pf:eq-compact-functors} with~$\Map(P,X)$. Since the target~$X$ of this pro-map is constant, the pro-mapping formula gives~$\colim_i\Map(P_i,X)$. By Theorem~\ref{thm:finite-duality} these are the terms on the left of~\eqref{pf:eq-compact-functors}.

Under the same correspondence~$F_i$ gives a map~$f_i:P_i\to B$, inducing~$f:P\to B$. Incorporating~$\eta$ amounts to taking the homotopy fibre at~$f$ of
\begin{equation*}
 \Map(P,X)\longrightarrow\Map(P,B)\,.
\end{equation*}
Restrict the indexing category to~$I_{/i}$ so that the point at which we take the fibre is represented throughout. Filtered colimits of spaces commute with finite limits. Applying the pro-mapping formula to both terms therefore gives the colimit of the homotopy fibres at~$f_i|_{P_j}$, as in~\eqref{pf:eq-compact-lifts}. A point, path or specified higher simplex is finite data in this filtered colimit, so it descends after refinement.
\end{proof}

In a Postnikov problem the stage carrying~$F$ need not be a stage on which the obstruction vanishes. The correct group in which to test the obstruction allows both the cocycle and a possible primitive to be pulled back further.

\begin{corollary}[Continuous obstruction and space of sections]
\label{pf:cor-continuous-obstruction}
Let~$1\leq r\leq n+1$ and let~$A$ be a local system of finite abelian groups on a~$\pi$-finite~$(n+1)$-type~$B$. Suppose~$u:X\to B$ is a torsor under~$K_B(A,r)$ with class~$[\kappa]\in H^{r+1}(B;A)$. Its total space~$X$ is then a~$\pi$-finite~$(n+1)$-type.

Let~$F:\mathcal L_n(B)\to\mathcal C_n(P)$ correspond to~$f:P\to B$ represented by~$f_i:P_i\to B$. For each~$j\to i$ let~$f_j$ be the induced map on~$P_j$. Put
\begin{equation}\label{pf:eq-continuous-cohomology}
 H^q_{\mathrm{cont}}(P;f^*A)
   =\colim_{(j\to i)\in(I_{/i})^{\op}}
       H^q(P_j;f_j^*A)\qquad(q\geq0)\,.
\end{equation}
The obstruction to extending~$F$ along~$u^*:\mathcal L_n(B)\to\mathcal L_n(X)$ is
\begin{equation}\label{pf:eq-continuous-obstruction}
 o(F,u)=[f_i^*\kappa]_{\mathrm{cont}}
          \in H^{r+1}_{\mathrm{cont}}(P;f^*A)\,.
\end{equation}
An extension exists if and only if~$o(F,u)=0$, equivalently if~$f_j^*[\kappa]=0$ for some~$j\to i$.

When nonempty, the extension space~$\operatorname{Lift}_F(u^*)$ is a torsor under the abelian group object
\begin{equation}\label{pf:eq-continuous-lift-group}
 \mathcal H^r_{\mathrm{cont}}(P;f^*A)
   =\colim_{(j\to i)\in(I_{/i})^{\op}}
      \Gamma_{P_j}K_{P_j}(f_j^*A,r)\,.
\end{equation}
Its components form a torsor under~$H^r_{\mathrm{cont}}(P;f^*A)$. For any extension~$L$,
\begin{equation}\label{pf:eq-continuous-lift-homotopy}
 \pi_\ell(\operatorname{Lift}_F(u^*),L)
    \cong H^{r-\ell}_{\mathrm{cont}}(P;f^*A)
       \quad(1\leq\ell\leq r),
 \qquad
 \pi_\ell=0\quad(\ell>r)\,.
\end{equation}
These assertions allow all source stages~$P_j$ in the given range, without requiring them to be~$(r-1)$-truncated.
\end{corollary}

\begin{proof}
At stage~$P_j$ a lift is a section of~$f_j^*X\to P_j$. By Lemma~\ref{lem:postnikov-affine} it is a path from zero to~$f_j^*\kappa$ in the space~$\Gamma_{P_j}K_{P_j}(f_j^*A,r+1)$. This uses the full base~$P_j$ and requires no further truncation of it. The path exists precisely when~$f_j^*[\kappa]$ vanishes. A class in~\eqref{pf:eq-continuous-cohomology} is zero just when it becomes zero at a refinement, so Corollary~\ref{pf:cor-certificates} gives the claimed criterion.

If we choose one such path, its pullbacks give compatible origins over a cofinal system of refinements. Taking differences with these origins identifies the extension spaces with the respective section groups~$\Gamma_{P_j}K_{P_j}(f_j^*A,r)$. Passing to the colimit gives the torsor under~\eqref{pf:eq-continuous-lift-group}. The formula
\begin{equation*}
 \pi_\ell\Gamma_{P_j}K_{P_j}(f_j^*A,r)
     =H^{r-\ell}(P_j;f_j^*A)
       \qquad(0\leq\ell\leq r)
\end{equation*}
follows from~\eqref{eq:postnikov-section-homotopy}. Its filtered colimit gives the assertion on components and~\eqref{pf:eq-continuous-lift-homotopy}, since homotopy groups commute with filtered colimits of spaces.
\end{proof}

\subsection{One atlas for the whole category}

In the last two corollaries a refinement could depend on the problem being solved. We now impose the condition of Theorem~\ref{hr:thm-atlas} once for the whole category. The test for this stronger condition is the finiteness of the entire space of models.

\begin{theorem}[Uniform finite parameters]
\label{pf:thm-uniform}
For~$P\in\operatorname{Pro}(\Sps_{\pi,\leq n+1})$ the following conditions are equivalent.
\begin{enumerate}
\item The terminal object of~$\mathcal C_n(P)$ has a finite cover by noninitial objects~$U_a$ such that each object in~$\mathcal C_n(P)/U_a$ admits an effective epimorphism from a finite coproduct of copies of the slice terminal object~$U_a$.
\item The space~$\Mod_n(\mathcal C_n(P))$ is~$\pi$-finite.
\item The pro-object~$P$ is equivalent to a constant~$\pi$-finite~$(n+1)$-type~$M$.
\item For such an~$M$ there is an equivalence~$\mathcal C_n(P)\simeq\mathcal L_n(M)$.
\end{enumerate}
When these conditions hold,~$M$ identifies canonically with the full space of finite models of~$\mathcal C_n(P)$.

For any~$P$, each prescribed finite family in~$\mathcal C_n(P)$ becomes constant on the members of some finite coherent cover of the terminal object.
\end{theorem}

\begin{proof}
By Lemma~\ref{pf:lem-site} the category satisfies the ambient hypotheses of Theorem~\ref{hr:thm-atlas}. Hence an atlas as in~\textup{(i)} gives a presentation by a~$\pi$-finite~$(n+1)$-type, and Theorem~\ref{hr:thm-models} identifies that type with the model space. This proves~\textup{(ii)}.

Suppose now that~$M=\operatorname{mat}(P)$, identified by~\eqref{pf:eq-models} with the model space, is~$\pi$-finite. Being a limit of~$(n+1)$-types it is itself an~$(n+1)$-type. We can therefore use the limit cone to construct the pro-morphism
\begin{equation*}
 \varepsilon:\operatorname{const}(M)\longrightarrow P\,.
\end{equation*}
Under~$\Map(\operatorname{const}(M),P)\simeq\Map(M,\operatorname{mat}(P))$ this is the identity of~$M$. Its materialization is consequently an equivalence. Conservativity gives~\textup{(iii)}. A constant presentation gives~\textup{(iv)} by definition, and Proposition~\ref{hc:prop-converse} supplies the atlas in~\textup{(i)}. For the empty space one uses the empty covering family.

For the last assertion choose one stage~$P_i$ representing all the given objects. Pull its point atlas back to~$\mathcal X_P$, discarding any initial members. The family over each member of this cover is constant with value its fibre at the chosen point of~$P_i$. The stage~$i$ may depend on the chosen family.
\end{proof}

\begin{corollary}[The visible pro-homotopy type]
\label{pf:cor-visible}
For~$P\in\operatorname{Pro}(\Sps_\pi)$ with no uniform truncation bound, define~$\mathcal C_n(P)$ by~\eqref{pf:eq-continuous-families} and let~$P^{(n+1)}=\{\tau_{\leq n+1}P_i\}_i$. Then
\begin{equation*}
 \mathcal C_n(P)\simeq\mathcal C_n(P^{(n+1)}),
 \qquad
 \Mod_n(\mathcal C_n(P))
      \simeq\operatorname{mat}(P^{(n+1)})\,.
\end{equation*}
The uniform finite parameter condition is equivalent to constancy of~$P^{(n+1)}$ as a~$\pi$-finite prospace.
\end{corollary}

\begin{proof}
Lemma~\ref{lem:base-truncation} identifies the family categories before and after truncation at each stage, compatibly with pullback. Their filtered colimits agree, so Theorems~\ref{pf:thm-duality} and~\ref{pf:thm-uniform} apply to the truncated system.
\end{proof}

\subsection{Pro-objects and representability of sections}

For an individual exact functor~$F$ we need only record which objects acquire sections under~$F$. In the finite case the object~$F_!(1)$ did this. An exact functor between categories of continuous families may have no left adjoint, as the forgetful functor on finite continuous~$\mathbb Z_p$-sets will illustrate. There is still a canonical way to arrange all the candidate parameters, each with its chosen section, into a cofiltered system.

\begin{proposition}[Continuous parameters and slice factorizations]
\label{pf:prop-pro-parameter}
For profinite~$(n+1)$-types~$P,Q$ write~$\C=\mathcal C_n(Q)$ and~$\D=\mathcal C_n(P)$. For each exact functor~$F:\C\to\D$ there is a pro-object~$\widehat P_F$ of~$\C$ characterized by natural equivalences
\begin{equation}\label{pf:eq-pro-parameter}
 \Map_{\operatorname{Pro}(\C)}(\widehat P_F,A)
 \simeq \Map_\D(1_\D,F(A))
 \simeq \mathcal R_A(F)\,.
\end{equation}
Here~$A\in\C$ also denotes its constant pro-object, and a factorization in~$\mathcal R_A(F)$ includes a chosen identification of the composite with~$F$.

The functor~$F$ is fully faithful precisely when~$\widehat P_F$ is terminal. For any section~$a:1_\D\to F(A)$, the corresponding functor~$J_a$ of~\eqref{eq:section-factor-functor} is fully faithful precisely when~$\widehat P_F\to A$ is an equivalence. In particular a slice factorization with fully faithful second functor exists if and only if~$\widehat P_F$ is equivalent to a constant pro-object.
\end{proposition}

\begin{proof}
Put~$S(V)=\Map_\D(1_\D,F(V))$. Its category of elements~$\mathcal I$ is the left fibration over~$\C$ with objects~$(V,v)$ for~$v\in S(V)$. A map from~$(V,v)$ to~$(A,a)$ is a map~$g:V\to A$ together with a path~$S(g)v\simeq a$. Since~$S$ preserves finite limits, a finite diagram of such pairs has a limit. Take the limit of the underlying objects and use the compatible points to obtain the point of its image under~$S$. The same comparison on cones proves the universal property. Thus~$\mathcal I$ is essentially small and cofiltered.

Take the projection~$(V,v)\mapsto V$ for~$\widehat P_F$. The pro-mapping formula gives the comparison
\begin{equation*}
 \Map_{\operatorname{Pro}(\C)}(\widehat P_F,A)
 \simeq\colim_{(V,v)\in\mathcal I^{\op}}\Map_\C(V,A)
 \xrightarrow{\ \sim\ } S(A)\,.
\end{equation*}
The last map evaluates~$g$ on~$v$. To check the equivalence as spaces, take the fibre over~$a\in S(A)$. Pullback in spaces preserves colimits, so the fibre is the colimit of the spaces of maps~$(V,v)\to(A,a)$ over~$\mathcal I^{\op}$. This is the groupoid completion of~$(\mathcal I_{/(A,a)})^{\op}$, contractible because the identity of~$(A,a)$ is initial there. Maps to constants determine a pro-object by Yoneda and the pro-mapping formula. This proves the first assertion of~\eqref{pf:eq-pro-parameter}.

For the second, we first verify that the slice still has the form of a category of continuous families. Represent~$A$ by~$Z_i\to Q_i$ and for~$j\to i$ put~$Z_j=Q_j\times_{Q_i}Z_i$. With~$I$ indexing~$Q$,
\begin{equation*}
 \C/A\simeq\colim_{(j\to i)\in(I_{/i})^{\op}}\mathcal L_n(Z_j)
      =\mathcal C_n(\{Z_j\})\,,
\end{equation*}
since every arrow into~$A$ descends after refinement and mapping spaces over~$A$ are fibres, which commute with filtered colimits. We used~\eqref{eq:slice-as-family-category} at each stage. The exact functor categories defining~$\mathcal R_A(F)$ are therefore groupoids by Theorem~\ref{pf:thm-duality}. As in Theorem~\ref{thm:universal-parameter}\textup{(i)}, a factorization gives a section by applying its second functor to the diagonal of~$A$. Conversely pullback along that section gives~$J_a$. An object $b:B\to A$ of the slice is the pullback of the diagonal along $\pi_A^*b:\pi_A^*B\to\pi_A^*A$. This identifies the two constructions as inverse on the full spaces of choices.

It remains to explain why a comparison of sections tests full faithfulness. For~$U,V\in\C$, choose a common finite stage. The family of maps between their fibres is again a family of~$\pi$-finite~$n$-types and commutes with base change. Its image in~$\C$ represents~$V^U$, since the exponential adjunction holds at every refinement and passes to the filtered colimit of mapping spaces. Theorem~\ref{pf:thm-duality} describes~$F$ as pullback along a pro-map~$P\to Q$. Its composite to the chosen stage~$Q_i$ is represented by some~$P_j\to Q_i$. Pullback along this map preserves the fibrewise exponential, so~$F(V^U)\simeq F(V)^{F(U)}$.

Consequently the section comparison at~$V^U$ is precisely the map on mapping spaces from~$U$ to~$V$. Taking~$U=1_\C$ also gives the converse test. Thus~$F$ is fully faithful if and only if~$\Map_\C(1_\C,-)\to S$ is an equivalence, or equivalently if~$\widehat P_F\to1_\C$ is an equivalence.

Let~$a$ correspond to~$\widehat P_F\to A$. If~$J_a$ is fully faithful, comparing sections of~$\pi_A^*V$ gives~$\Map_\C(A,V)\simeq S(V)$ for all~$V$, by precomposition with this very map. Hence the map is an equivalence. Conversely, if it is an equivalence,~$a$ corresponds to~$\id_A$ under the resulting representation of~$S$. For~$b:B\to A$ we get
\begin{align*}
 \Map_\D(1_\D,J_a(b))
 &\simeq\operatorname{hofib}_{a}\bigl(S(B)\to S(A)\bigr)\\
 &\simeq\operatorname{hofib}_{\id_A}\bigl(\Map_\C(A,B)\to\Map_\C(A,A)\bigr)
 \simeq\Sec_\C(b)\,.
\end{align*}
These identifications make the section comparison for~$J_a$ an equivalence. Applying the preceding test in~$\C/A$ proves full faithfulness.
\end{proof}

\begin{example}[Finite continuous sets for the $p$-adic integers]
\label{pf:ex-zp}
Take~$P=\{B(\mathbb Z/p^r)\}_{r\geq1}$ with the quotient maps. At~$n=0$ the category~$\mathcal C_0(P)$ consists of finite continuous~$\mathbb Z_p$-sets. The regular orbits~$Q_r=\mathbb Z_p/p^r\mathbb Z_p$ trivialize every given finite collection of such sets once~$r$ is large enough. Indeed one may choose~$r$ so that~$p^r\mathbb Z_p$ fixes every point in the collection.

Apply this observation to a proposed finite atlas. The next orbit~$Q_{r+1}$ has no point fixed by~$p^r\mathbb Z_p$. For each nonempty atlas member~$U$, an equivariant section of~$Q_{r+1}\times U\to U$ would give an equivariant map~$U\to Q_{r+1}$, which cannot exist by the stabilizer condition. This noninitial slice object cannot be covered by copies of the terminal object. Thus every proposed atlas fails already on the next orbit.

For all~$n\geq0$ Theorem~\ref{pf:thm-uniform} gives the same conclusion, since
\begin{equation*}
 \Mod_n(\mathcal C_n(P))
       \simeq B(\mathbb Z_p^{\mathrm{disc}})
\end{equation*}
has infinite fundamental group. The transition homomorphisms are surjective, so the inverse system has trivial~$\lim^1$ and the homotopy limit is connected. Its loop space is the ordinary inverse limit group regarded as a discrete space.

The same orbits determine the parameter for the forgetful functor~$\omega:\mathcal C_0(P)\to\operatorname{FinSet}$. Evaluation at the zero coset gives
\begin{equation*}
 \colim_r\Hom_{\mathbb Z_p}(Q_r,A)
   =\bigcup_r A^{p^r\mathbb Z_p}=\omega(A)
\end{equation*}
for every finite continuous set~$A$. By Proposition~\ref{pf:prop-pro-parameter},~$\widehat P_\omega$ is precisely the tower~$\{Q_r\}$. If a finite~$Q$ represented~$\omega$, testing on the empty set would force~$Q$ to be nonempty. Choose~$r$ so that~$p^r\mathbb Z_p$ fixes~$Q$ pointwise. Then~$\Hom_{\mathbb Z_p}(Q,Q_{r+1})$ is empty although~$\omega(Q_{r+1})$ is nonempty. Thus no single slice gives a fully faithful second functor, and~$\omega$ has no left adjoint, since~$\omega_!(1)$ would have represented it.
\end{example}

\begin{example}[What the ordinary space of models forgets]
\label{pf:ex-cantor}
For the Cantor profinite set~$K=\{0,1\}^{\mathbb N}$ let~$K'=K\amalg\{*\}$. At every~$n\geq0$, materialization gives the underlying discrete sets as the respective model spaces in~\eqref{pf:eq-models} of~$\mathcal C_n(K)$ and~$\mathcal C_n(K')$. These sets have the same cardinality, so the two spaces of models are equivalent.

The categories themselves detect the added point. A subterminal family at a finite stage is specified by the subset where its fibre is nonempty. Pulling back these subsets gives precisely the clopen sets, since every clopen subset of a profinite set comes from a finite quotient. Thus the subobject posets of the terminal objects are the two Boolean algebras of clopen sets. In~$K$ any nonempty clopen set contains a cylinder, which splits into two nonempty clopen cylinders. Its Boolean algebra is atomless. In~$K'$ the singleton~$\{*\}$ is an atom. An equivalence of categories would identify their subobject posets, which is impossible.

The distinction in Theorem~\ref{pf:thm-duality} is the specification of a pro-morphism. Materialization detects whether that morphism is an equivalence. A bijection of the two sets of models here cannot come from such a morphism.
\end{example}

\section{Further questions}

For the regular orbit of a finite group, the same object represents
the underlying set functor and trivializes the category on its
slice. In the continuous example these roles separate. For a given
map of profinite spaces, can one tell from its fibres when the
pro-object of Proposition~\ref{pf:prop-pro-parameter} is represented
by a single object? If it is, what more is needed to extend the
adjunction at the terminal object to a left adjoint on the entire
category? In the finite case relative truncation answers both
questions and yields Proposition~\ref{prop:universal-parameter-calculus}.

The lifting problem has a related dependence on choices. At one
Postnikov stage the lower markings affect the group of components
of the self-equivalences in the cyclic calculation. At the next
stage, a choice of lift enters the obstruction itself. For spaces
with several nonzero higher homotopy groups, which components of
the first space of fully faithful lifts survive all the subsequent
obstructions?

A syntactic treatment would have to produce the component lifts
and effective presentations of Section~\ref{sec:comparison} from
formation and elimination rules. It would also have to express the
section $u_F$ and the cochains representing the relative obstruction.
There is a quantitative question even when these data are explicitly
available. Truncation bounds the number of simplicial degrees, but
the sets of simplices in those degrees can grow. What hypotheses on
a system of finite approximations bound their sizes and the stage
at which a specified lift in Section~\ref{pf:section} first exists?

\renewcommand*{\bibfont}{\normalfont\small}
\printbibliography
\end{document}